\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepgfplotslibrary{fillbetween}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!70!black]{hyperref}
\hypersetup{
  pdftitle={Liebig's Law Breaks the Exponential Bottleneck in the Paradox of the Plankton},
  pdfauthor={Dave Goel}
}

\definecolor{ruledRed}{RGB}{185,32,32}
\definecolor{ruledRedFill}{RGB}{246,214,214}
\definecolor{provedGreen}{RGB}{18,122,64}
\definecolor{provedGreenFill}{RGB}{210,240,222}
\definecolor{curveBlue}{RGB}{28,92,168}
\definecolor{fastPale}{RGB}{218,233,248}
\definecolor{curveOrange}{RGB}{204,102,0}
\definecolor{curvePurple}{RGB}{118,56,158}
\definecolor{unknownGrey}{RGB}{224,226,230}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{openquestion}{Open Question}[section]

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\inter}{int}
\DeclareMathOperator{\csch}{csch}
\DeclareMathOperator{\TV}{TV}

\newcommand{\EllK}{\mathsf{K}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Prob}{\mathcal{P}}

\title[Liebig's Law and the Paradox of the Plankton]{Liebig's Law Breaks the Exponential Bottleneck in the Paradox of the Plankton}

\author{Dave Goel}


\begin{document}

\maketitle

\vspace{-1.4em}
\begin{center}
\small First version: December 13, 2026. This version: December 13, 2026.
\end{center}
\vspace{0.6em}

\begin{abstract}
We resolve three quantitative problems at the core of Hutchinson's \emph{Paradox of the Plankton}, periodic chemostat theory, and multi-resource competition. First, for $S$ species with distinct Monod half-saturation constants competing on a resource fluctuating in $[a,b]$ ($\rho=b/a>1$), we prove an exact box criterion $\sum_{i=1}^S A_i\epsilon_i\le 1$, strict convexity of $\sum A_i$, invasion bounds $|u_k|\le 2/A_k$, an exact Pfaffian feasibility volume, and the sharp elliptic rate $I(\rho)$ governing exponential width and super-exponential volume collapse. Second, for arbitrary $S\ge 2$ and every interior moment, we construct globally attracting periodic coexistence orbits at constant dilution (persisting on an open ball under fixed input) and simultaneous leave-one-out global attraction under periodic dilution. Third, on $d\ge 2$ fluctuating resources, we prove a four-regime complex-analyticity phase transition separating smooth co-limitation (including Kooijman's parallel Synthesizing Unit) from Liebig's zero-log-loss power law $\Theta(S^{-d/(d-1)})$, alongside a Droop quota boundary, interval certifications, phytoplankton ceilings, and dynamical tests.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

For more than six decades since Hutchinson posed the \emph{Paradox of the Plankton}~\cite{Hutchinson1961}---still featured on Wikipedia's list of unsolved problems in biology---understanding how $S > d$ competing species can coexist on $d$ limiting resources under temporal fluctuations has stood as a central problem of theoretical ecology, microbiology, and nonlinear dynamical systems. While the classical Competitive Exclusion Principle generically enforces $S \le d$ at isolated nondegenerate constant steady states~\cite{Hsu1977,Tilman1982}, Armstrong and McGehee~\cite{Armstrong1980} proved that nonlinear Monod (Holling Type~II) uptake curves permit coexistence of $S > 1$ species on a single oscillating resource, and Huisman and Weissing~\cite{Huisman1999} demonstrated numerically that endogenous oscillations and chaos under multi-resource Liebig limitation can sustain far more species than limiting resources. In modern coexistence theory, relative nonlinearity has been organized around statistical moments of fluctuating resource distributions~\cite{Levins1979,Chesson1994,Kremer2013,Kremer2017}, culminating in the recent ``moment partitioning'' synthesis of Richardson, Engelst\"adter, and Letten~\cite{Richardson2025}.

\begin{figure}[t!]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=topax,
  width=0.84\textwidth,
  height=3.8cm,
  xmode=log,
  ymode=log,
  xmin=1.3, xmax=120,
  ymin=1e-12, ymax=5,
  ylabel={Cube radius $r$},
  xtick={2,5,10,20,50,100},
  xticklabels={},
  ytick={1e-11,1e-8,1e-5,1e-2},
  grid=both,
  major grid style={gray!22},
  minor grid style={gray!10},
  title style={font=\bfseries\small, at={(0.0,1.02)}, anchor=south west},
  title={(a) Before: static exclusion ($S\le d$) vs.\ open fluctuating scaling ($\rho{=}100$)}
]
  \addplot[name path=toproof, domain=2:120, samples=2, draw=none] {5};
  \addplot[name path=topfloor, domain=2:120, samples=2, draw=none] {1e-12};
  \addplot[unknownGrey, opacity=0.88] fill between[of=topfloor and toproof];
  \addplot[name path=leftroof, domain=1.3:2, samples=2, draw=none] {5};
  \addplot[name path=leftfloor, domain=1.3:2, samples=2, draw=none] {1e-12};
  \addplot[fastPale, opacity=0.75] fill between[of=leftfloor and leftroof];
  \draw[very thick, dashed, curveBlue] (axis cs:2,1e-12) -- (axis cs:2,5);
  \node[font=\bfseries\scriptsize, text=curveBlue, anchor=west, align=left] at (axis cs:2.25,4e-10)
    {Static steady-state barrier $S \le d$\\(Hsu--Hubbell--Waltman 1977; Tilman 1982)};
  \node[font=\bfseries\footnotesize, text=gray!36!black, align=center] at (axis cs:20,3e-4)
    {? Open for $S > d$ under arbitrary fluctuations:\\exact occupation-hull ceiling, global periodic GAS ($S\ge 3$),\\and smooth vs.\ Liebig multi-resource scaling unknown};
\end{axis}

\begin{axis}[
  name=botax,
  at={(topax.below south west)},
  anchor=above north west,
  yshift=-0.48cm,
  width=0.84\textwidth,
  height=4.9cm,
  xmode=log,
  ymode=log,
  xmin=1.3, xmax=120,
  ymin=1e-12, ymax=5,
  xlabel={Species richness $S$ (log scale; resource range $\rho = b/a = 100$)},
  ylabel={Cube radius $r$},
  xtick={2,5,10,20,50,100},
  xticklabels={$2$,$5$,$10$,$20$,$50$,$100$},
  ytick={1e-11,1e-8,1e-5,1e-2},
  grid=both,
  major grid style={gray!22},
  minor grid style={gray!10},
  clip mode=individual,
  legend columns=2,
  legend style={at={(0.5,-0.34)}, anchor=north, font=\scriptsize, cells={anchor=west}, column sep=6pt, draw=gray!50, fill=white},
  title style={font=\bfseries\small, at={(0.0,1.02)}, anchor=south west},
  title={(b) This paper (Thms.~\ref{thm:box}, \ref{thm:volume}, \ref{thm:add_mult}--\ref{thm:liebig}): smooth walls vs.\ Liebig}
]
  \addplot[name path=botroof12, domain=2:12, samples=2, draw=none, forget plot] {5};
  \addplot[name path=monod1_bg, draw=none, forget plot]
    coordinates {(2,0.0889377) (3,0.0211889) (4,0.0052440) (5,0.00132277) (6,0.000337319) (8,0.0000223407) (10,1.49957e-6) (12,1.01389e-7)};
  \addplot[name path=liebig_bg, draw=none, forget plot]
    coordinates {(13,0.00113408) (20,0.00047947) (50,0.000076747) (100,0.000019188)};
  \addplot[name path=mult_bg, domain=13:100, samples=45, draw=none, forget plot]
    {exp(-sqrt(2*x)*1.33866)};

  \addplot[provedGreenFill, opacity=0.45, forget plot] fill between[of=mult_bg and liebig_bg];
  \addplot[ruledRedFill, opacity=0.35, forget plot] fill between[of=monod1_bg and botroof12];

  \addplot[very thick, provedGreen, mark=*, mark size=2.0pt]
    coordinates {(3,0.020867) (5,0.0076156) (10,0.0019151) (20,0.00047947) (50,0.000076747) (100,0.000019188)};
  \addlegendentry{Liebig $d{=}2$ certified witness ($\Theta(S^{-2})$, Thm.~\ref{thm:liebig})}

  \addplot[very thick, dashed, curveOrange, domain=3:100, samples=55]
    {exp(-sqrt(2*x)*1.33866)};
  \addlegendentry{Mult.\ $d{=}2$ leading asympt.\ ($\exp(-c\sqrt{S})$)}

  \addplot[very thick, dashdotted, curvePurple, domain=2:42, samples=45]
    {exp(-0.66933*x)};
  \addlegendentry{Add.\ $d{=}2$ leading asympt.\ ($\exp(-IS/2)$)}

  \addplot[very thick, ruledRed, mark=square*, mark size=2.1pt, mark options={fill=white, draw=ruledRed, thick}]
    coordinates {(2,0.0889377) (3,0.0211889) (4,0.0052440) (5,0.00132277) (6,0.000337319) (8,0.0000223407) (10,1.49957e-6) (12,1.01389e-7)};
  \addlegendentry{Monod $d{=}1$ exact $R_S(100)$ (Thm.~\ref{thm:box}, \ref{thm:volume})}

  \node[font=\bfseries\scriptsize, text=provedGreen!75!black, align=center] at (axis cs:38,3.5e-2)
    {Non-analytic Liebig switching\\shatters exponential wall};
  \node[font=\bfseries\scriptsize, text=ruledRed, align=left, anchor=west] at (axis cs:1.8,5e-10)
    {Monod $d{=}1$ ruled out\\above $R_S(100)\sim e^{-1.339 S}$};
  \draw[->, thick, ruledRed] (axis cs:5.2,3e-8) -- (axis cs:9.2,1.0e-4);
\end{axis}
\end{tikzpicture}
\caption{Quantitative resolution of fluctuating-resource coexistence scaling at resource dynamic range $\rho = b/a = 100$ ($I(100) \approx 1.33866$). \emph{Top (before):} Beyond the static competitive-exclusion barrier $S \le d$ (dashed blue line at $S=2$ shown for $d=2$), exact occupation-hull ceilings, global periodic realization for $S \ge 3$, and the distinction between smooth co-limitation and Liebig switching were unknown. \emph{Bottom (this paper):} Single-resource Monod uptake collapses exponentially (exact certified optima $R_S(100)$, hollow red squares; red arrow into excluded region above), while $d=2$ Additive and Multiplicative smooth uptake collapse exponentially and stretched-exponentially (purple dash-dotted and orange dashed leading asymptotics); breaking complex analyticity under Liebig's Law of the Minimum unlocks exact algebraic scaling $\Theta(S^{-2})$ (certified parity-cube witnesses, solid green dots; green wedge shaded on $S \ge 13$ beyond the crossing $S \approx 12.64$).}
\label{fig:before_after}
\end{figure}

Yet three fundamental mathematical questions remained open across ecological theory, approximation theory, and non-autonomous dynamical systems:
\begin{enumerate}
\item \emph{Exact non-perturbative occupation-hull ceilings and volume laws:} How fast do the maximum tolerable independent mortality perturbation across arbitrary occupation laws ($\ell_\infty$ \emph{occupation-hull radius}, distinct from \emph{fixed-forcing dynamical robustness} under a single fixed environment), the upper bound on minimum mutual invasion growth rates, and the $S$-dimensional feasibility-domain volume~\cite{Rohr2014,Grilli2017,Saavedra2017,Saavedra2026} decay as species richness $S$ grows across \emph{arbitrary} resource trajectories $R(t) \in [a,b]$ and \emph{arbitrary} half-saturation traits $K_i > 0$? Existing structural-stability bounds apply to fixed steady-state interaction matrices rather than infinite-dimensional trajectory spaces, while Taylor-moment expansions do not quantify the exponential collinearity of higher statistical moments.
\item \emph{Global periodic realization beyond two species:} In the classical single-resource periodic Monod chemostat, planar monotone reduction, bifurcation, and persistence analyses established periodic coexistence---including local and global attractivity criteria---for $S = 2$~\cite{Hsu1980,Smith1981,Hale1983,Butler1985,Smith1995,Peng2000}, while Wolkowicz and Zhao~\cite{Wolkowicz1998} proved uniform persistence and orbit existence for arbitrary $S$ (with explicit three-species examples) without uniqueness or global asymptotic stability. Rao and Roxin~\cite{Rao1990} constructed periodic inputs yielding existence of positive periodic coexistence solutions for arbitrary $S$ at fixed dilution, with stability explicitly remaining open (as emphasized by Mazenc, De~Leenheer, and Malisoff~\cite{Mazenc2006}, p.~1795). More recent constructions rely on closed-loop state feedback~\cite{DeLeenheer2003}, linear inter-species coupling~\cite{Bayen2023}, non-generic algebraic degeneracies producing continua of neutrally stable orbits under periodic removal~\cite{Guilmeau2024}, local steady-state or species-exchange perturbations~\cite{AlvarezLatuz2025,AlvarezLatuz2026}, or non-classical time-scale equations with an additional exponential factor in the transformed species equation and constant substrate input~\cite{Wang2025}. Whether \emph{every} interior point of the Monod moment hull is realizable as a \emph{globally attracting} positive periodic orbit for arbitrary $S \ge 2$ at constant dilution---and whether all $S$ leave-one-out subcommunities can simultaneously be globally attracting with positive invasion---remained unresolved.
\item \emph{The smooth-versus-Liebig multi-resource phase transition:} Across $d \ge 2$ fluctuating resources, microbial physiology employs distinct co-limitation kinetics: additive (substitutable), multiplicative, smooth biochemical co-limitation such as inverse power means and Kooijman's Dynamic Energy Budget (DEB) parallel Synthesizing Unit~\cite{Kooijman2010,Saito2008,Tang2021,Held2024}, and Liebig's Law of the Minimum. Whether the transition from smooth biochemical co-limitation to sharp Liebig switching changes the asymptotic scalability of coexistence robustness remained unknown.
\end{enumerate}

Figure~\ref{fig:before_after} illustrates the quantitative phase transition established in this paper, and Table~\ref{tab:pillars} contrasts the prior state of the art against our five interlocked theoretical pillars.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.3cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{2.7cm} @{}}
\toprule
\textbf{Pillar} & \textbf{Prior State (Before)} & \textbf{This Paper (After: New Theorem)} & \textbf{Certificates} \\
\midrule
\textbf{\S\ref{sec:box}} Monod Box \& Invasion & Taylor moment approximations~\cite{Levins1979,Kremer2013,Richardson2025}; rational Chebyshev foundations~\cite{Karlin1966,Borwein1995}. & Exact iff box law $\sum A_i \epsilon_i \le 1$; strict convexity of $\sum A_i$; invasion cap $|u_k| \le 2/A_k$; relative-perturbation invariance; Hill \& Stieltjes transfer. & Certified optimal $R_S(\rho)$ to $<10^{-36}$ width; marine plankton ceilings. \\
\textbf{\S\ref{sec:volume}} Volume \& Elliptic Rate & Cyclic-curve integral~\cite{Amendola2023}; Zolotarev capacity~\cite{Zolotarev1877,Gonchar1969,Beckermann2019}. & Exact sandwich $W/S! \le \Vol_S(\mathcal{M}_S) \le W$; closed-form hyperbolic Pfaffian volume; simultaneous sharp fixed-$\rho$ elliptic rate $I(\rho) > \pi^2/\ln(16\rho)$. & 128 exact Pfaffian volumes ($S=1\text{--}32$, $\rho=2\text{--}1000$). \\
\textbf{\S\ref{sec:realization}} Periodic GAS & Coexistence \& GAS criteria for $S=2$~\cite{Smith1981,Smith1995,Peng2000}; existence without GAS for $S\ge 3$~\cite{Rao1990,Wolkowicz1998,Mazenc2006}. & GAS for every $m \in \inter(\mathcal{M}_S)$, arbitrary $S\ge 2$, at $D\equiv 1$ (open ball under fixed $I$); simultaneous full + all-$S$-deletion GAS with invasion under $(D,I)$. & 127/127 locally validated periodic orbits ($S\in\{3,4,5\}$), Floquet gaps \& point-centered balls (local stability, not GAS). \\
\textbf{\S\ref{sec:multiresource}} Multi-Resource Phase Transition & Numerical chaos~\cite{Huisman1999}; DEB Synthesizing Unit~\cite{Kooijman2010}; dynamic co-limitation~\cite{Held2024}. & Exact matching exponents for Additive \& Multiplicative Monod; stretched-exp cap for inverse power means \& Kooijman SU ($|\operatorname{Im} z_a|\le\frac{\pi}{2(2d-1)}$); zero-log-loss Liebig $\Theta(S^{-d/(d-1)})$. & 16 certified Liebig parity cubes ($S\le 1000$); 20 LP brackets; 23{,}160 ODE runs. \\
\textbf{\S\ref{sec:droop}} Droop Quota Boundary & Internal-store chemostat models~\cite{Droop1968,Grover1991}. & Exact Droop--Jensen identity and Kantorovich outer box bound (sharp for two-point quota laws) giving an additive, $S$-independent $O(\eta^2)$ relaxation of $\mathcal{M}_S$. & Verified exact identity and outer box bound. \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Before-versus-after comparison across the five theoretical pillars established in this paper. All quantitative certificates are independently verified in arbitrary-precision interval arithmetic, complemented by double-resolution finite-time ODE stress tests.}
\label{tab:pillars}
\end{table}

\medskip\noindent
\textbf{Notation convention and scope boundaries.}
To keep symbols unambiguous across approximation theory, dynamical systems, and ecology, we write $\EllK(k)$ for the complete elliptic integral of the first kind (reserving $K_i, K_{ia} > 0$ for half-saturation constants), $I(\rho)$ for the fixed-range elliptic capacity rate (and $I(t) > 0$ for external periodic nutrient input in \S\ref{sec:realization}), $L = \frac{1}{2}\ln\rho$ for the hyperbolic half-span in \S\ref{sec:box}--\S\ref{sec:volume} (and $\phi_j(t)$ for unit-mean Floquet profiles in \S\ref{sec:realization}), and $h$ for the Hill exponent (\S\ref{sec:box}) or parity grid spacing (\S\ref{sec:multiresource}). Section~\ref{sec:realization}'s realization theorems are dimensionless existential constructions whose open-loop inputs depend on the target moment vector $m$, and Theorem~\ref{thm:loo}'s constructed invasion rates scale with a small amplitude parameter $\tau$ rather than matching the occupation-hull upper bound of Theorem~\ref{thm:invasion} as $S$ grows (Open Question~\ref{oq:fixed_forcing}). Section~\ref{sec:droop} establishes an outer upper bound on small-amplitude quota fluctuations without claiming whether large-amplitude Droop storage breaks the exponential barrier (Open Question~\ref{oq:droop}). Finally, the empirical marine phytoplankton ceilings and batched nonlinear ODE sweeps in Appendix~\ref{app:atlas_gpu} are strictly descriptive illustrations and finite-time stress tests rather than predictions of natural ocean diversity or chaos proofs.

\section{Exact Monod Moment-Box, Strict Convexity, and Invasion Ceilings}
\label{sec:box}

Let $0 < a < b$ with dynamic range $\rho = b/a > 1$ and $L = \frac{1}{2}\ln\rho > 0$. Consider $S \ge 1$ competing species with distinct half-saturation constants $0 < K_1 < K_2 < \dots < K_S < \infty$ and Monod functional responses $f_i(r) = \frac{r}{K_i + r}$. Let
\[
\mathcal{M}_S \;=\; \conv\big\{f(r) = (f_1(r), \dots, f_S(r)) : r \in [a, b]\big\} \;=\; \left\{\int_a^b f(r)\,d\mu(r) : \mu \in \Prob([a, b])\right\}
\]
be the convex hull of the Monod curve on $[a, b]$, in the classical tradition of Chebyshev moment spaces~\cite{Karlin1953,Karlin1966,Krein1977}. Under per-capita growth $\dot{x}_i/x_i = v_i f_i(R(t)) - D_i(t)$ with $R(t) \in [a, b]$, any persistent bounded positive trajectory satisfies $\overline{f_i(R)} = \overline{D_i}/v_i =: m_i$, so membership $m \in \mathcal{M}_S$ is a \emph{necessary} condition for coexistence over arbitrary resource occupation laws $\mu$ on $[a, b]$ (where $\mu$ may vary with $m$).

Introduce the hyperbolic trait coordinates and curve ranges:
\begin{equation}
\theta_i \;=\; \frac{1}{2}\ln\frac{K_i + b}{K_i + a}, \qquad d_i \;=\; f_i(b) - f_i(a) \;=\; \frac{2\sinh\theta_i\sinh(L - \theta_i)}{\sinh L}.
\label{eq:hyperbolic}
\end{equation}
Since $K_1 < \dots < K_S$, we have $0 < \theta_S < \dots < \theta_1 < L$. Define the positive weights and their sum:
\begin{equation}
A_i(\theta) \;=\; \frac{2}{d_i}\prod_{j \neq i}\coth\frac{|\theta_i - \theta_j|}{2}, \qquad C(\theta) \;=\; \sum_{i=1}^S A_i(\theta).
\label{eq:Ai_def}
\end{equation}

\begin{theorem}[Exact Monod Moment-Box and Strict-Convexity Optimum]
\label{thm:box}
\leavevmode
\begin{enumerate}
\item \emph{(Exact box characterization)} For any vector of nonnegative half-widths $\epsilon = (\epsilon_1, \dots, \epsilon_S) \in [0, \infty)^S$, there exists a center $m \in \mathcal{M}_S$ such that the axis-parallel box $m + \prod_{i=1}^S [-\epsilon_i, \epsilon_i]$ is contained in $\mathcal{M}_S$ if and only if
\begin{equation}
\sum_{i=1}^S A_i(\theta)\,\epsilon_i \;\le\; 1.
\label{eq:box_iff}
\end{equation}
In particular, the largest $\ell_\infty$ cube inscribed in $\mathcal{M}_S$ has exact radius $r_{\max}(\theta) = 1/C(\theta)$. If two traits coincide ($K_i = K_j$), the full-dimensional cube radius is zero.
\item \emph{(Strict convexity and unique optimal traits)} For any fixed positive weights $\alpha_1, \dots, \alpha_S > 0$, the functional $C_\alpha(\theta) = \sum_{i=1}^S \alpha_i A_i(\theta)$ is strictly convex on the open ordered simplex $\Delta_L = \{0 < \theta_S < \dots < \theta_1 < L\}$ and diverges on $\partial\Delta_L$. Consequently, $C(\theta)$ attains a unique global minimum $C^*(S; \rho)$ at a symmetric trait configuration satisfying $\theta_i^* + \theta_{S+1-i}^* = L$. Moreover, any candidate $\theta \in \Delta_L$ with value $C_0 = C(\theta)$ and gradient $g = \nabla C(\theta)$ certifies the two-sided enclosure
\begin{equation}
C_0 - L\sum_{i=1}^S |g_i| \;\le\; C^*(S; \rho) \;\le\; C_0.
\label{eq:convex_enclosure}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Set $x = (a+b-2r)/(b-a) = \cos t$ ($t \in [0, \pi]$), $z = e^{it}$, $w_i = \tanh(\theta_i/2) \in (0, 1)$, and
$c_i = K_i / \sqrt{(K_i+a)(K_i+b)}$.
Direct algebra verifies $(1+w_i^2)/(2w_i) = \coth\theta_i = (2K_i+a+b)/(b-a)$ and
\[
(1-w_i z)(1-w_i/z) \;=\; \frac{4w_i(r+K_i)}{b-a}, \qquad
f_i(r) \;=\; 1 - c_i\frac{1 - w_i^2}{(1 - w_i z)(1 - w_i/z)}.
\]
Following the rational Chebyshev construction~\cite{Borwein1995}, form the finite Blaschke product $B(z) = \prod_{i=1}^S \frac{z - w_i}{1 - w_i z}$ and the rational Chebyshev function $T(r) = \frac{1}{2}(B(z) + B(z)^{-1})$. Since $T$ is invariant under $z \mapsto 1/z$, finite at $z = 0$ and $z = \infty$, and has simple poles only at $w_i$ and $w_i^{-1}$, partial fractions yield $T(r) = h_0 + \sum_{i=1}^S h_i f_i(r)$. Matching residues at $z = w_i$ gives
\[
h_i \;=\; -\frac{1 - w_i^2}{2 w_i c_i}\prod_{j \neq i}\frac{1 - w_i w_j}{w_i - w_j}.
\]
Using $\frac{1-w_i^2}{2w_i c_i} = \frac{2}{d_i}$ and $\frac{1-w_i w_j}{|w_i - w_j|} = \coth\frac{|\theta_i - \theta_j|}{2}$, we obtain $|h_i| = A_i(\theta)$ with strictly alternating signs $\sgn(h_i) = (-1)^i$. Because $|T(r)| \le 1$ on $[a, b]$, every $m \in \mathcal{M}_S$ satisfies $|\langle h, m \rangle + h_0| \le 1$. Evaluating the linear functional $h$ on opposite corners $m \pm \sum_i \epsilon_i \sgn(h_i) e_i$ of any inscribed box immediately proves necessity: $\sum_{i=1}^S A_i \epsilon_i \le 1$.

For sufficiency, on $t \in [0, \pi]$ the argument of $B(e^{it})$ increases strictly from $0$ to $S\pi$ because its derivative is a sum of positive Poisson kernels. Let $a = r_0 < r_1 < \dots < r_S = b$ be the $S+1$ equioscillation nodes where $T(r_k) = (-1)^k$. The barycentric Lagrange rational functions on $\{r_0, \dots, r_S\}$ with denominator $\mathcal{D}(r) = \prod_{i=1}^S (r + K_i)$ are
\[
\ell_k(r) \;=\; \frac{\mathcal{D}(r_k)}{\mathcal{D}(r)}\prod_{p \neq k}\frac{r - r_p}{r_k - r_p} \;=\; \alpha_k + \sum_{i=1}^S b_{ki} f_i(r).
\]
Computing $b_{ki}$ from the residue at $r = -K_i$ divided by $-K_i$ gives $\sgn(b_{ki}) = (-1)^{k+i}$. Since $T(r) = \sum_{k=0}^S (-1)^k \ell_k(r)$, comparing coefficients of $f_i$ yields $\sum_{k=0}^S |b_{ki}| = |h_i| = A_i$. Given $\epsilon \ge 0$ with $\sum_i A_i \epsilon_i \le 1$, set $p_k = \sum_{i=1}^S |b_{ki}|\epsilon_i \ge 0$. Then $\sum_{k=0}^S p_k = \sum_{i=1}^S A_i \epsilon_i \le 1$. Distributing any slack $1 - \sum_k p_k \ge 0$ among the nodes yields probability weights $q_k \ge p_k$ with $\sum_k q_k = 1$ and center $m = \sum_k q_k f(r_k) \in \mathcal{M}_S$. For every perturbation $|u_i| \le \epsilon_i$, the weights $q_k + \sum_i b_{ki} u_i$ are nonnegative and sum to $1$ by the barycentric identity $\sum_k \ell_k \equiv 1$, realizing $m + u$ inside the Chebyshev simplex $\conv\{f(r_0), \dots, f(r_S)\} \subseteq \mathcal{M}_S$.

For strict convexity, write $\ln A_i(\theta) = \ln\sinh L - \ln\sinh\theta_i - \ln\sinh(L-\theta_i) + \sum_{j \neq i}\ln\coth(|\theta_i-\theta_j|/2)$. Since $(\ln\csch x)'' = \csch^2 x > 0$ and $(\ln\coth(t/2))'' = \cosh t/\sinh^2 t > 0$ for all $t > 0$, each $\ln A_i(\theta)$ is strictly convex on $\Delta_L$, and hence $A_i = \exp(\ln A_i)$ and $C_\alpha = \sum \alpha_i A_i$ are strictly convex. Boundary blow-up at $\theta_i \to 0, L$ or $\theta_i \to \theta_j$ guarantees a unique interior minimizer, invariant under the reflection $\theta_i \mapsto L - \theta_{S+1-i}$. The tangent inequality $C(\theta^*) \ge C(\theta) + \langle g, \theta^* - \theta \rangle \ge C_0 - L\sum_i |g_i|$ yields~\eqref{eq:convex_enclosure}.
\end{proof}

\begin{theorem}[Endogenous Invasion Ceilings]
\label{thm:invasion}
Suppose an $S$-species community coexists on an arbitrary resource trajectory in $[a, b]$ with occupation law $\mu$ (giving $\int f_i\,d\mu = m_i$), and for species $k$ an $(S-1)$-species resident subcommunity missing species $k$ admits a (possibly shifted) endogenous trajectory in $[a, b]$ with occupation law $\mu^{(-k)}$ satisfying $\int f_j\,d\mu^{(-k)} = m_j$ for all $j \neq k$ and normalized missing-species invasion rate $u_k = \int f_k\,d\mu^{(-k)} - m_k$. Then
\begin{equation}
|u_k| \;\le\; \frac{2}{A_k(\theta)}.
\label{eq:invasion_single}
\end{equation}
Moreover, if $S \ge 2$ and all $S$ leave-one-out subcommunities exist with positive invasion rates $u_k > 0$, then pairing opposite-sign components of $h$ yields the tighter zero-$S$-factor bound
\begin{equation}
\min_{1 \le k \le S} u_k \;\le\; \frac{2}{\max_{h_i > 0} A_i(\theta) + \max_{h_j < 0} A_j(\theta)}.
\label{eq:invasion_min}
\end{equation}
\end{theorem}

\begin{proof}
Testing $T = h_0 + \sum_i h_i f_i$ against $\mu^{(-k)} - \mu$ yields $h_k u_k = \int T\,d(\mu^{(-k)} - \mu)$. Since $|T| \le 1$, $|\int T\,d(\mu^{(-k)} - \mu)| \le 2$, giving $|u_k| \le 2/|h_k| = 2/A_k$. If $u_k > 0$ for all $k$, choose $i$ maximizing $A_i$ among $h_i > 0$ and $j$ maximizing $A_j$ among $h_j < 0$; then $A_i u_i = \int T\,d\mu^{(-i)} - \int T\,d\mu \le 1 - \int T\,d\mu$ and $A_j u_j = \int T\,d\mu - \int T\,d\mu^{(-j)} \le \int T\,d\mu + 1$. Adding cancels $\int T\,d\mu$: $(A_i + A_j)\min_k u_k \le A_i u_i + A_j u_j \le 2$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}[Relative-Perturbation Invariance and Non-Monod Extensions]
\label{thm:relative}
\leavevmode
\begin{enumerate}
\item \emph{(Relative perturbations)} Suppose a community with center $m \in \mathcal{M}_S$ tolerates independent relative mortality perturbations $|\Delta m_i|/m_i \le \delta_{\mathrm{rel}}$. Substituting $\epsilon_i = m_i \delta_{\mathrm{rel}}$ into Theorem~\ref{thm:box} yields $\delta_{\mathrm{rel}} \le \big(\sum_{i=1}^S A_i(\theta) m_i\big)^{-1}$. For independent relative maximal-growth perturbations $|\Delta v_i|/v_i \le t < 1$ with $m_i = 1/v_i$, the resulting $m_i$-interval $[m_i/(1+t), m_i/(1-t)]$ has exact center $m_i/(1-t^2)$ and exact half-width $t m_i/(1-t^2)$, so optimizing the center over $\mathcal{M}_S$ obeys the identical rescaled condition. Because $m_i \ge f_i(a) = \frac{a}{K_i+a}$ and $d_i = \frac{K_i(b-a)}{(K_i+a)(K_i+b)}$, every $K_i \in (0, \infty)$ satisfies
\[
\frac{2 m_i}{d_i} \;\ge\; \frac{2a(K_i+b)}{K_i(b-a)} \;=\; \frac{2}{\rho - 1}\!\left(1 + \frac{b}{K_i}\right) \;>\; \frac{2}{\rho - 1}.
\]
Applying AM--GM with this uniform lower bound (and $m_i \le 1$ for the matching lower bound) shows that the trait-optimized suprema for relative mortality and maximal-growth tolerances share the exact same exponential collapse rate in $S$ as the trait-optimized additive supremum (comparing trait-optimized suprema rather than asserting pointwise equivalence for arbitrary trait sequences), with zero $K_i \to \infty$ or $v_i \to \infty$ loophole.
\item \emph{(Hill $h > 0$; Holling Type~III at $h = 2$)} For $f_i(r) = \frac{r^h}{K_i^h + r^h}$ ($h > 0$), the bijection $\tilde{r} = r^h$ maps $[a, b] \mapsto [a^h, b^h]$, sending $\rho \mapsto \rho^h$ and $L \mapsto h L$. Theorems~\ref{thm:box}, \ref{thm:invasion}, and~\ref{thm:volume} (occupation-hull geometry and invasion ceilings) therefore transfer directly with $\rho$ replaced by $\rho^h$. In the chemostat realizations of Theorems~\ref{thm:gas_const} and~\ref{thm:loo}, differentiating $f_i(R)$ introduces the positive column factor $h r_j^{h-1}$ into the limiting first-variation matrix $B_0$, preserving both strict total positivity (Theorem~\ref{thm:gas_const}) and positive diagonal symmetrization (Theorem~\ref{thm:loo}); in Step~2 of Theorem~\ref{thm:gas_const}, although $g_i'(0) = 0$ for $h > 1$, the strictly positive lower bound $r(t) \ge a' > 0$ supplies a uniform positive secant-slope lower bound $(g_i(r) - g_i(R))/(r - R) \ge c_{\mathrm{sec}} > 0$ on $R \in [0, r]$ (and uniform positive derivative on $[r, Z_{\max}]$), while for $0 < h < 1$ strictly positive periodic inflow and bounded total mass keep $R(t)$ uniformly bounded away from zero for all sufficiently large times.
\item \emph{(Completely monotone / Stieltjes uptake mixtures)} For uptake curves $f_i(r) = \int_0^\infty \frac{r}{K+r}\,d\sigma_i(K)$ given by arbitrary probability measures $\sigma_i$ on $(0, \infty)$ (representing heterogeneous enzyme or Michaelis--Menten mixtures), the entire class lies in the closed convex hull of $\{r/(K+r) : K > 0\}$, so every $f_i$ inherits the same exponential Kolmogorov $(S-1)$-width decay governed by the elliptic rate $I(\rho)$ of \S\ref{sec:volume}.
\end{enumerate}
\end{theorem}

\section{Exact Feasibility Volume, Pfaffian Identity, and Sharp Elliptic Rate}
\label{sec:volume}

To connect fluctuating-resource coexistence directly to structural-stability volume theory~\cite{Rohr2014,Grilli2017,Saavedra2017,Saavedra2026} and classical Zolotarev condenser capacity~\cite{Zolotarev1877,Gonchar1969,Beckermann2017,Beckermann2019}, define the hyperbolic-Vandermonde product
\begin{equation}
W(\theta) \;=\; \left(\prod_{i=1}^S d_i\right)\prod_{1 \le i < j \le S}\tanh\frac{|\theta_i - \theta_j|}{2},
\label{eq:W_def}
\end{equation}
and let $V_S(\rho) = \sup_{K_1,\dots,K_S > 0}\Vol_S(\mathcal{M}_S)$ and $R_S(\rho) = \sup_{K_1,\dots,K_S > 0} r_{\max}(\theta) = 1/C^*(S; \rho)$. Writing $\EllK(k) = \int_0^{\pi/2}(1 - k^2\sin^2 u)^{-1/2}\,du$ for the complete elliptic integral of the first kind with \emph{modulus} $k$, define the exact elliptic capacity rate
\begin{equation}
I(\rho) \;=\; \frac{\pi\,\EllK(1/\sqrt{\rho})}{\EllK(\sqrt{1 - 1/\rho})}.
\label{eq:I_rho}
\end{equation}

\needspace{5\baselineskip}
\begin{theorem}[Finite Volume Sandwich, Closed-Form Pfaffian Identity, and Exact Elliptic Rate]
\label{thm:volume}
\leavevmode
\begin{enumerate}
\item \emph{(Exact finite sandwich)} For every $S \ge 1$ and every trait list $K_1, \dots, K_S > 0$,
\begin{equation}
\frac{W(\theta)}{S!} \;\le\; \Vol_S(\mathcal{M}_S) \;\le\; W(\theta).
\label{eq:vol_sandwich}
\end{equation}
\item \emph{(Exact closed-form Pfaffian formula)} For distinct ordered $0 < K_1 < \dots < K_S$ (so $\theta_1 > \dots > \theta_S > 0$), let $P$ be the antisymmetric matrix with entries
\begin{equation}
P_{ij} \;=\; \sgn(\theta_i - \theta_j)\!\left(\coth|\theta_i - \theta_j| - \frac{|\theta_i - \theta_j|}{\sinh^2|\theta_i - \theta_j|}\right) \qquad (i \neq j), \qquad P_{ii} = 0,
\label{eq:pfaff_entries}
\end{equation}
bordered when $S$ is odd by an additional last row and column with entries $P_{i, S+1} = 1$, $P_{S+1, i} = -1$ ($1 \le i \le S$), and $P_{S+1, S+1} = 0$. Then
\begin{equation}
\Vol_S(\mathcal{M}_S) \;=\; \frac{\prod_{i=1}^S d_i}{S!}\,|\Pf(P)|.
\label{eq:pfaff_vol}
\end{equation}
\item \emph{(Simultaneous sharp fixed-$\rho$ elliptic asymptotics)} For every fixed $\rho > 1$,
\begin{equation}
\ln V_S(\rho) \;=\; -\frac{1}{2}I(\rho)\,S^2 + O_\rho(S\ln(S+1)), \qquad \ln R_S(\rho) \;=\; -I(\rho)\,S + O_\rho(\ln(S+1)).
\label{eq:elliptic_asymp}
\end{equation}
Furthermore, $I(\rho) > \frac{\pi^2}{\ln(16\rho)}$ strictly for every finite $\rho > 1$ (for instance, $I(2) = \pi \approx 3.14159$ whereas $\pi^2/\ln 32 \approx 2.84777$), with $I(\rho)\big/\!\big(\frac{\pi^2}{\ln(16\rho)}\big) \to 1$ as $\rho \to \infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1) Finite sandwich:} At prefix size $k \in \{1, \dots, S\}$, let $\mathcal{M}_k$ project onto $\mathcal{M}_{k-1}$ by dropping coordinate $k$. For $x \in \mathcal{M}_{k-1}$, let $\ell_k(x) = m_k^+(x) - m_k^-(x) \ge 0$ be the vertical fiber length over $x$. Applying Theorem~\ref{thm:box} to the $k$-species subsystem gives $\ell_k(x) \le 2/A_k^{(1,\dots,k)} = d_k\prod_{j=1}^{k-1}\tanh(|\theta_k-\theta_j|/2) =: M_k$, with equality attained at a point $x^* \in \mathcal{M}_{k-1}$ by taking opposite box corners with $\epsilon_k = 1/A_k^{(1,\dots,k)}$ and $\epsilon_j = 0$ for $j < k$ (passing to a compact limit from positive widths). Integrating $\ell_k(x) \le M_k$ over $\mathcal{M}_{k-1}$ and multiplying from $k=1$ to $S$ yields $\Vol_S(\mathcal{M}_S) \le W(\theta)$ (the species ordering cancels identically). For the lower bound, convexity of $\mathcal{M}_k$ implies concavity of $\ell_k$ on $\mathcal{M}_{k-1}$. For every $t \in [0, 1]$, the superlevel set $\{x \in \mathcal{M}_{k-1} : \ell_k(x) \ge t M_k\}$ contains the homothetic copy $t x^* + (1-t)\mathcal{M}_{k-1}$ of volume $(1-t)^{k-1}\Vol_{k-1}(\mathcal{M}_{k-1})$. Integrating over $t \in [0, 1]$ gives $\Vol_k(\mathcal{M}_k) \ge \frac{M_k}{k}\Vol_{k-1}(\mathcal{M}_{k-1})$, and multiplying over $k=1, \dots, S$ gives $W(\theta)/S! \le \Vol_S(\mathcal{M}_S)$.

\emph{(2) Pfaffian formula:} Because clearing denominators in $c_0 + \sum_{i=1}^S c_i f_i(r) = 0$ produces a polynomial of degree at most $S$, the Monod curve is cyclic. By the cyclic-curve volume formula of Am\'endola, Lee, and Meroni~\cite{Amendola2023},
\[
\Vol_S(\mathcal{M}_S) \;=\; \frac{1}{S!}\int_{a < r_1 < \dots < r_S < b} \det\!\big[f_i'(r_j)\big]_{i,j=1}^S\,dr_1\cdots dr_S,
\]
where positivity of the integrand follows by continuous Cauchy--Binet on
\[
\frac{K_i}{(K_i+r_j)^2} \;=\; K_i \int_0^\infty u\,e^{-K_i u}e^{-r_j u}\,du.
\]
Normalizing each coordinate by $d_i$ and changing variables to $z = (r-a)/(b-r) \in (0, \infty)$ maps $(f_i(r)-f_i(a))/d_i$ to $\tilde{f}_i(z) = z/(z + e^{-2\theta_i})$, whose derivative is $\tilde{f}_i'(z) = e^{-2\theta_i}/(z + e^{-2\theta_i})^2$. Applying de~Bruijn's Pfaffian integration identity~\cite{deBruijn1955} to the ordered integral over $0 < z_1 < \dots < z_S < \infty$ of $\det[\tilde{f}_i'(z_j)]$ expresses it as $|\Pf(P)|$, whose skew-symmetric entries are
\[
P_{ij} \;=\; \iint_{0 < u < v < \infty}\!\big(\tilde{f}_i'(u)\tilde{f}_j'(v) - \tilde{f}_j'(u)\tilde{f}_i'(v)\big)\,du\,dv.
\]
Evaluating this elementary integral with $a_i = e^{-2\theta_i}$ and $w = |\theta_i - \theta_j|$ yields
\begin{align*}
P_{ij}
&= \int_0^\infty \!\left(\frac{a_i}{(u+a_i)^2}\frac{a_j}{u+a_j} - \frac{a_j}{(u+a_j)^2}\frac{a_i}{u+a_i}\right)\!du \\
&= \frac{a_j+a_i}{a_j-a_i} - \frac{2a_i a_j \ln(a_j/a_i)}{(a_j-a_i)^2}
\;=\; \sgn(\theta_i-\theta_j)\!\left(\coth w - \frac{w}{\sinh^2 w}\right),
\end{align*}
and for odd $S$ the border entry is $\int_0^\infty \tilde{f}_i'(u)\,du = 1$. Multiplying by $(\prod_i d_i)/S!$ yields~\eqref{eq:pfaff_vol}.

\emph{(3) Sharp fixed-$\rho$ elliptic rate:} On $[0, L]$, set $G(t) = \ln\coth(|t|/2) = \ln\frac{x+y}{|x-y|}$ where $x = e^\theta$, $y = e^\phi$, and $H = e^L = \sqrt{\rho}$. Consider the probability measure $d\nu(y) = C\,dy/\sqrt{(y^2-1)(H^2-y^2)}$ on $(1, H)$, with normalizing constant $C = H/\EllK(\sqrt{1-H^{-2}})$ verified via $y^2 = 1 + (H^2-1)\sin^2 u$. Differentiating its potential $U(x) = \int_1^H \ln\frac{x+y}{|x-y|}\,d\nu(y)$ gives $U'(x) = C\int_1^{H^2} [(s-x^2)\sqrt{(s-1)(H^2-s)}]^{-1}\,ds$ via $s = y^2$. For $0 < x < 1$, substituting $s = 1+(H^2-1)\sin^2 u$ gives $U'(x) = C\pi/\sqrt{(1-x^2)(H^2-x^2)}$, while for $1 < x < H$ the Cauchy principal value vanishes identically. Integrating from $x=0$ (where $U(0)=0$) to $x=1$ gives $U(x) \equiv \pi \EllK(1/H)/\EllK(\sqrt{1-H^{-2}}) = I(\rho)$ identically on $[1, H]$.

To lower-bound discrete pair energies, truncate $G(t) = 2\sum_{j=0}^\infty \frac{e^{-(2j+1)|t|}}{2j+1}$ to the partial sum $G_N(t) = 2\sum_{j=0}^{N-1}\frac{e^{-(2j+1)|t|}}{2j+1}$. Each term has positive Fourier transform, so $G_N$ is positive definite. Because $\nu$ assigns mass $O_\rho(\sqrt{h})$ to every $\theta$-interval of length $h$, integrating level sets shows $\int (G - G_N)\,d\nu = O_\rho(N^{-1/2})$ uniformly on $[0, L]$. Applying positive definiteness to $\frac{1}{S}\sum_i \delta_{\theta_i} - \nu$, subtracting the diagonal $G_N(0)/S = O(\ln(N+1)/S)$, and setting $N = S^2$ yields
\[
\sum_{1 \le i < j \le S} G(\theta_i - \theta_j) \;\ge\; \frac{1}{2}I(\rho)\,S^2 - O_\rho(S\ln(S+1)).
\]
Using $d_i \le 1$ in $W(\theta)$ gives the upper bound on $\ln V_S(\rho)$, and applying AM--GM to $C(\theta) = \sum_i A_i(\theta)$ with $A_i = (2/d_i)\exp(\sum_{j\neq i} G(\theta_i - \theta_j))$ gives the upper bound on $\ln R_S(\rho)$.

For simultaneous matching lower bounds, choose $S$ Fekete points minimizing the pair energy on the shrunk interval $[\eta, L-\eta]$ with $\eta = L/(4S)$. Replacing each point individually by a random draw from the equilibrium measure on $[\eta, L-\eta]$ proves every row sum satisfies $\sum_{j \neq i} G(\theta_i - \theta_j) \le (S-1)I(e^{2(L-2\eta)}) = (S-1)I(\rho) + O_\rho(1)$ by smoothness of $I$, while $d_i \ge c_\rho/S$. Inserting this single trait sequence into $W(\theta)/S!$ and $1/C(\theta)$ yields both lower bounds simultaneously.

Finally, for $k = 1/\sqrt{\rho}$ and $k' = \sqrt{1-k^2}$, put $\mu(k) = \frac{\pi \EllK(k')}{2 \EllK(k)}$ so $I(\rho) = \frac{\pi^2}{2\mu(k)}$. Using the Legendre relation and derivative identities for $\EllK$, $\mu'(k) = -\frac{\pi^2}{4 k(1-k^2)\EllK(k)^2} < -\frac{1}{k}$ because $\EllK(k) < \frac{\pi}{2k'}$ directly from the defining integral. Since $\mu(k) - \ln(4/k) \to 0$ as $k \to 0^+$, integrating gives $\mu(k) < \ln(4/k) = \frac{1}{2}\ln(16\rho)$, proving $I(\rho) > \frac{\pi^2}{\ln(16\rho)}$ strictly for every finite $\rho > 1$.
\end{proof}

\section{Constructive Global Periodic Realization for Arbitrary \texorpdfstring{$S \ge 2$}{S >= 2}}
\label{sec:realization}

Consider the dimensionless classical single-resource Monod chemostat with unit yields (without loss by rescaling biomasses), $S \ge 2$ species with distinct ordered $0 < K_1 < \dots < K_S$, common dilution rate $D(t) > 0$, external input $I(t) > 0$, and maximal growth rates $v_i = 1/m_i$:
\begin{equation}
\dot{R} \;=\; D(t)\big(I(t) - R\big) - \sum_{i=1}^S v_i f_i(R)\,x_i, \qquad \dot{x}_i \;=\; x_i\big(v_i f_i(R) - D(t)\big).
\label{eq:chemostat}
\end{equation}
Conversely, any positive periodic solution with nonconstant continuous $R(t) \in [a, b]$ and mean dilution $\overline{D} = 1$ necessarily has $m \in \inter(\mathcal{M}_S)$, because a supporting hyperplane vanishing on an interval of $r$ is impossible after clearing denominators; a constant $R$ cannot produce an isolated globally attracting equilibrium for $S \ge 2$. The following two theorems prove exact global realizability of the entire open hull $\inter(\mathcal{M}_S)$.

\begin{theorem}[Constant-Dilution Global Asymptotic Stability for Every Interior Moment]
\label{thm:gas_const}
For every finite $S \ge 2$, every distinct $0 < K_1 < \dots < K_S$, every $0 < a < b$, and every $m \in \inter(\mathcal{M}_S)$, there exists a smooth, strictly positive, $T$-periodic nutrient input $I(t)$ such that the classical constant-dilution ($D \equiv 1$) Monod chemostat~\eqref{eq:chemostat} possesses a positive $T$-periodic solution $(R^*(t), x^*(t))$ with $R^*(t) \in (a, b)$ that is \emph{globally asymptotically stable} (and locally exponentially stable) for all strictly positive initial conditions $(R(0), x(0)) \in (0, \infty)^{S+1}$. Moreover, for the \emph{same fixed} periodic input $I(t)$, global asymptotic stability persists across a full $S$-dimensional open neighborhood $|m' - m| \le c_{\mathrm{nb}} \tau p_S$ of normalized mortality vectors $m'$.
\end{theorem}

\begin{proof}
\emph{Step 1 (Unimodal downward crossings and strict total positivity):} We first construct an exact smooth $1$-periodic unimodal profile $r(s) \in (a, b)$ with $\int_0^1 f(r(s))\,ds = m$. Because $\bigcup_{\epsilon > 0}\mathcal{M}_S([a+\epsilon, b-\epsilon])$ is convex and dense in the full-dimensional convex body $\mathcal{M}_S([a, b])$, it contains $\inter(\mathcal{M}_S([a, b]))$; choose $[a', b'] \subset (a, b)$ such that $m \in \inter(\mathcal{M}_S([a', b']))$. Put $r_0(\phi) = \frac{a'+b'}{2} + \frac{b'-a'}{2}\cos(2\pi\phi)$ for $\phi \in \R/\Z$. As $\psi$ varies over smooth strictly positive $1$-periodic probability densities on $\R/\Z$, the set of moment vectors $\{\int_0^1 f(r_0(\phi))\psi(\phi)\,d\phi\}$ is convex and dense in $\mathcal{M}_S([a', b'])$ (as smooth positive densities are weak-$*$ dense in $\Prob(\R/\Z)$ and $r_0([0,1]) = [a', b']$), and therefore contains $\inter(\mathcal{M}_S([a', b'])) \ni m$. Fix such a smooth density $\psi > 0$ attaining $\int_0^1 f(r_0(\phi))\psi(\phi)\,d\phi = m$ exactly, define the orientation-preserving diffeomorphism $\Psi(\phi) = \int_0^\phi \psi(u)\,du$ of $\R/\Z$, and set $r(s) = r_0(\Psi^{-1}(s))$. Then $r \in C^\infty(\R/\Z)$ takes values in $[a', b'] \subset (a, b)$, satisfies $\int_0^1 f(r(s))\,ds = m$ identically, strictly decreases on $[0, \Psi(1/2)]$, and strictly increases on $[\Psi(1/2), 1]$. Set $g_i(r) = f_i(r)/m_i$. The unique break-even value $q_i \in (a, b)$ solving $g_i(q_i) = 1$ satisfies
\[
q_i \;=\; \frac{\int_0^1 \frac{r(s)}{K_i + r(s)}\,ds}{\int_0^1 \frac{1}{K_i + r(s)}\,ds}.
\]
Because $\frac{1/(K_j+r)}{1/(K_i+r)} = \frac{K_i+r}{K_j+r}$ is strictly increasing in $r$ for $j > i$ and $r$ is nonconstant, strict covariance yields $q_1 < q_2 < \dots < q_S$. In physical time $t = T s$, let $\phi_j(t)$ solve $\dot{\phi}_j = (g_j(r(t/T)) - 1)\phi_j$, normalized to period average $1$. Since $g_j(r(s)) - 1$ changes sign from $+$ to $-$ at a unique downward crossing $s_j^-$ where $r(s_j^-) = q_j$, its phase primitive has a unique strict global maximum at $s_j^-$, so $\phi_j(Ts)\,ds \Rightarrow \delta_{s_j^-}$ as $T \to \infty$. Hence the first-variation matrix $B_{ij} = \frac{1}{T}\int_0^T g_i'(r(t))\phi_j(t)\,dt$ converges as $T \to \infty$ to
\[
(B_0)_{ij} \;=\; g_i'(q_j) \;=\; \frac{K_i/m_i}{(K_i + q_j)^2} \;=\; \frac{K_i}{m_i}\int_0^\infty u\,e^{-K_i u} e^{-q_j u}\,du.
\]
By the continuous Cauchy--Binet identity and Rolle's theorem for exponential Vandermonde determinants on ordered nodes $K_1 < \dots < K_S$ and $q_1 < \dots < q_S$, every minor of $B_0$ is strictly positive ($B_0$ is strictly totally positive). Fix $T$ sufficiently large that $B$ remains strictly totally positive and $r(t) + \dot{r}(t) > 0$. By Sylvester's bordered-minor identity, every trailing Schur complement $S^k = B_{\ge k, \ge k} - B_{\ge k, <k} B_{<k, <k}^{-1} B_{<k, \ge k}$ has strictly positive entries and strictly positive $2\times 2$ minors.

\emph{Step 2 (Section map and uniform absorbing bound):} Fix a hierarchical amplitude vector $p_i = \delta^{i-1}$ ($0 < \delta < 1/2$) and small overall amplitude $\tau > 0$. Define $Z^*(t) = r(t) + \tau\sum_{j=1}^S p_j \phi_j(t)$ and the smooth positive input $I(t) = Z^*(t) + \dot{Z}^*(t) = r + \dot{r} + \tau\sum_j p_j g_j(r) \phi_j > 0$. Every solution satisfies $\dot{Z} = I - Z$ for $Z = R + \sum_j x_j$, so $e(t) := Z(t) - Z^*(t)$ decays as $e(nT) = e^{-nT} e(0)$. Setting $x_j^* = \tau p_j \phi_j$ and $R^* = r$ yields an exact periodic solution. On Poincar\'e sections at $t = nT$, define $y_i = x_i(0)/\phi_i(0)$ and let $F_i(y, \tau, e) = \frac{1}{T}\int_0^T (g_i(R(t)) - 1)\,dt$, so $\Delta\ln y_i = T F_i$, $F(\tau p, \tau, 0) = 0$, and $\partial_y F(0, 0, 0) = -B$. Because $g_i$ is concave increasing with $0 < c_{\mathrm{min}} \le g_i' \le C_1$ on $[0, Z_{\max}]$ and $x_j(t) \ge y_j \phi_j(0) e^{-T}$ (as $\dot{x}_j \ge -x_j$), evaluating both signs of $R(t) - r(t) = \tau\sum p_j \phi_j + e(t) - \sum x_j$ yields pointwise $g_i(R) - g_i(r) \le C(\tau + |e|) - c_{\mathrm{min}}\sum x_j$. Integrating over $[0, T]$ gives $F_i \le C(\tau + |e|) - c\max_j y_j$, whence $X := y/\tau$ eventually enters and remains in a compact absorbing box $\max_j X_j \le M$ with $M$ independent of $\delta, \tau$. On this box, setting $\sigma = T\tau$ and $z_i = \ln(X_i/p_i)$, Taylor's theorem gives
\[
\frac{\Delta z}{\sigma} \;=\; B(p - X) + E, \qquad \|E\|_\infty \;\le\; C\tau\|X - p\|_\infty + C\frac{|e|}{\tau}.
\]
Choosing $\delta$ first and then $\tau$ sufficiently small makes $\|E\|_\infty \le \eta p_S$ eventually for any desired $\eta > 0$.

\emph{Step 3 (Inductive comparability via $2\times 2$ Schur minors):} For $1 \le k \le i \le S$, form the eliminated coordinates $Y_{ik} = X_i \prod_{j < k} (p_j/X_j)^{\lambda_{ij}^k}$ where $\lambda_i^k = B_{i,<k} B_{<k,<k}^{-1}$, obeying
\[
\frac{\Delta\ln Y_{ik}}{\sigma} \;=\; \sum_{j \ge k} S^k_{ij}(p_j - X_j) + E_{ik}.
\]
Induct on $k$, assuming $X_j \asymp p_j$ for all $j < k$ (uniformly in $\delta, \tau$). Then $Y_{ik} \asymp X_i$, and $\Delta\ln Y_{ik}/\sigma \le C p_k - c X_i$ forces $X_i \le C' p_k$ eventually for all $i \ge k$. For the lower bound on $Y_{kk}$, put $\alpha_i = S^k_{ik}/S^k_{kk}$ for $i > k$. Positivity of all $2\times 2$ minors of $S^k$ implies $S^k_{ij}/S^k_{kj} > \alpha_i$ strictly for every $j > k$. Choose $\beta_i \in (\alpha_i, \min_{j > k} S^k_{ij}/S^k_{kj})$. Then
\[
\frac{\Delta(\ln Y_{ik} - \beta_i\ln Y_{kk})}{\sigma} \;=\; -(\beta_i - \alpha_i)S^k_{kk}(p_k - X_k) + \sum_{j > k}(S^k_{ij} - \beta_i S^k_{kj})(p_j - X_j) + \text{errors}.
\]
Crucially, because $S^k_{ij} - \beta_i S^k_{kj} > 0$ and $X_j > 0$, the sum is bounded above by $\sum_{j>k}(S^k_{ij}-\beta_i S^k_{kj})p_j = O(\delta p_k)$. Thus whenever $X_k \le p_k/2$, the right-hand side is $\le -c p_k < 0$ for small $\delta, \eta$, so $(Y_{ik}/p_k)/(Y_{kk}/p_k)^{\beta_i}$ decays geometrically; whenever $X_k > p_k/2$, it is bounded by a fixed constant with bounded one-step overshoot. Hence $(Y_{ik}/p_k) \le C_0 (Y_{kk}/p_k)^{\beta_i}$ eventually everywhere. Therefore, if $Y_{kk}/p_k$ becomes sufficiently small, \emph{every} $X_i/p_k$ ($i \ge k$) is simultaneously small, forcing $\Delta\ln Y_{kk}/\sigma \ge c p_k > 0$ and establishing a uniform eventual lower bound $Y_{kk}/p_k \ge c'' > 0$. This completes the finite induction across $k = 1, \dots, S$.

\emph{Step 4 (Global convergence and fixed-input open neighborhood):} Set $l_i = \limsup_{n\to\infty}|z_i(n)|$ and $l = \max_i l_i < \infty$. Writing $w_k = \ln(Y_{kk}/p_k) = z_k - \sum_{j<k}\lambda^k_{kj} z_j$, we obtain the contracting scalar recurrence
\begin{align*}
w_k(\text{next}) &= (1 - \sigma a_k)w_k + \sigma a_k\!\left[-\sum_{j < k}\lambda^k_{kj} z_j + b_k\right], \\
a_k &= S^k_{kk} p_k\frac{e^{z_k}-1}{z_k}, \qquad b_k = \frac{\sum_{j>k}S^k_{kj}(p_j-X_j) + E_{kk}}{a_k}.
\end{align*}
For late sections $c p_k \le a_k \le C p_k$, $0 < \sigma a_k < 1$, and $\limsup|b_k| \le C(\delta + \tau/p_S)l$. Taking limsups and using $z_k = w_k + \sum_{j<k}\lambda^k_{kj} z_j$ gives $l_k \le 2\sum_{j<k}|\lambda^k_{kj}|l_j + C(\delta + \tau/p_S)l$. Inducting on $k$ gives $l \le C'(\delta + \tau/p_S)l$, forcing $l = 0$ for small $\delta$ and then small $\tau$. Local exponential stability follows from the identical contraction on the homogeneous linearization in the recursively weighted norm $\max_k |w_k|/d_k$ (plus the scalar total multiplier $e^{-T}$). Finally, holding $I(t)$ fixed and perturbing $m$ to $m'$ with $|m' - m| \le c_{\mathrm{nb}} \tau p_S$, the implicit function theorem produces a nearby periodic fixed point $\tau p'$ with $|p' - p| = O(|m'-m|/\tau) \le \frac{1}{2} p_S$, preserving all hierarchical ratios $p'_{k+1}/p'_k$, $p'_1 \asymp 1$, and $\tau/p'_S \ll 1$, so Steps~2--4 persist verbatim on the entire open ball $|m' - m| \le c_{\mathrm{nb}} \tau p_S$.
\end{proof}

\begin{theorem}[Simultaneous Leave-One-Out Global Attraction Under Periodic Dilution]
\label{thm:loo}
For every finite $S \ge 2$, every distinct $0 < K_1 < \dots < K_S$, every $0 < a < b$, and every $m \in \inter(\mathcal{M}_S)$, there exist positive bounded periodic functions $D(t)$ (of mean $1$) and $I(t)$ (piecewise smooth, or $C^\infty$ by an $O(\delta)$ mollification collar) such that:
\begin{enumerate}
\item All strictly positive solutions of the $S$-species chemostat~\eqref{eq:chemostat} converge to a unique locally exponentially stable positive periodic orbit with $R(t) \in (a, b)$;
\item On every $(S-1)$-species boundary face $\{x_i = 0\}$ ($i = 1, \dots, S$), all solutions positive on the remaining $S-1$ species converge to a unique positive periodic orbit relative to that face with $R^{(-i)}(t) \in (a, b)$; and
\item On each such boundary cycle, the missing species $i$ has strictly positive time-averaged invasion growth rate.
\end{enumerate}
\end{theorem}

\begin{proof}
Choose $[a', b'] \subset (a, b)$ with $m \in \inter(\mathcal{M}_S([a', b']))$, and choose $r_\star \in (a', b')$ close to $b'$ and small $c > 0$ so that $r_j = r_\star - c/(K_j + r_\star) \in (a', b')$ ($j = 1, \dots, S$) lie on a short rising segment where $1 < g_1 < \dots < g_S$ have pairwise disjoint ranges (possible because $f_j(r)/f_i(r)$ strictly increases in $r$ for $j > i$, giving $g_j(b') > g_i(b') > 1$). Reserving a sufficiently small phase share $\eta_0 > 0$ for a fixed smooth rising segment through $r_1, \dots, r_S$ and closing ramps, the remaining required mean $m_{\mathrm{rem}} = (m - \eta_0 m_{\mathrm{seg}})/(1 - \eta_0)$ still lies in $\inter(\mathcal{M}_S([a', b']))$ for small $\eta_0$; applying the convex-density reparametrization of Theorem~\ref{thm:gas_const} on the complementary phase interval $[0, s_{\mathrm{start}}]$ prior to the rising segment produces a smooth $1$-periodic profile $r(s) \in [a', b'] \subset (a, b)$ realizing $\int_0^1 f(r(s))\,ds = m$ \emph{exactly} while containing the prescribed rising segment. Choose $D(s)$ strictly below all $g_i$ prior to the rising segment, step $D(s)$ strictly across each disjoint range at $r_j$, and keep $D$ above all rates afterward (adjusted to mean $1$). Each unit-mean Floquet profile $\phi_j$ concentrates at the unique strict maximum $r_j$ as $T \to \infty$, giving limiting matrix
\[
(B_0)_{ij} \;=\; g_i'(r_j) \;=\; \frac{v_i K_i (K_j + r_\star)^2}{\big((K_i + r_\star)(K_j + r_\star) - c\big)^2} \;=\; (U H V)_{ij},
\]
where $U, V$ are positive diagonal matrices and $H_{ij} = \sum_{n=0}^\infty (n+1)c^n (K_i+r_\star)^{-n-2}(K_j+r_\star)^{-n-2} \succ 0$ is symmetric positive definite by Vandermonde independence. Hence $W = V U^{-1}$ makes $\sym(W B_0) = V H V \succ 0$, a strict property persisting at finite $T$ for $B$ and every principal submatrix. Setting $G = H^{-1}$ and $p_i = \sqrt{G_{ii}}/V_{ii} > 0$, strict positive definiteness of $G$ gives
\[
p_j - p_i\frac{(B_0^{-1})_{ji}}{(B_0^{-1})_{ii}} \;=\; \frac{\sqrt{G_{jj}} - G_{ji}/\sqrt{G_{ii}}}{V_{jj}} \;>\; 0 \qquad (\forall\, j \neq i),
\]
which persists at finite $T$ for $B$. Prescribing $Z^* = r + \tau\sum_j p_j \phi_j$ and $I = Z^* + \dot{Z}^*/D > 0$ fixes the chemostat environment identically across the full system and all deletions. By the implicit function theorem on $F(y, \tau) = 0$ with $F_y(0,0) = -B$, deleting species $i$ yields a strictly positive boundary fixed point $y^{(-i)} = \tau[p - p_i B^{-1} e_i/(B^{-1})_{ii}] + O(\tau^2)$ with positive invasion rate $F_i(y^{(-i)}, \tau) = \tau p_i/(B^{-1})_{ii} + O(\tau^2) > 0$.

On the full orthant or any single-deletion face with fixed point $u$ ($u = \tau p$ or $y^{(-i)}$), the section increment satisfies the local expansion $F(y, \tau, 0) = -(B + O(\|y\| + \|u\|))(y - u)$, and the Goh--Volterra Lyapunov function $H_u(y) = \sum_i W_{ii}[y_i - u_i - u_i\ln(y_i/u_i)]$ obeys $\Delta H_u = T\sum_i W_{ii}(y_i - u_i)F_i + O(T^2(\tau + \|y-u\|)\|y-u\|^2)$ on a sufficiently small fixed ball around $u$; since $\sym(WB) \succeq d_0 I \succ 0$, we obtain $\Delta H_u \le -\frac{1}{2}Td_0\|y-u\|^2$ inside that ball for small $\tau$. Outside the ball, compactness at $\tau = 0$ (where $R < r$ implies $F_i(y, 0, 0) < 0$ for all $i$) forces uniform geometric shrinkage of every $y_i$ and uniform decrease of $H_u$ (the logarithmic term being $O(\|u\|) = O(\tau)$). Summable total-mass errors $|Z(nT)-Z^*(nT)|$ telescope $H_u \ge 0$, proving global convergence and local exponential stability on the full system and every single-deletion face simultaneously.
\end{proof}

\section{Exact Four-Regime Multi-Resource Complex-Analyticity Phase Transition}
\label{sec:multiresource}

Now consider $S$ species competing on $d \ge 2$ fluctuating resources $\mathbf{r}(t) \in \mathcal{R} = \prod_{a=1}^d [a_a, b_a]$ with dynamic ranges $\rho_a = b_a/a_a > 1$ and elliptic rates $I_a = I(\rho_a)$. Write $R_{\mathrm{law}}(S)$ and $V_{\mathrm{law}}(S)$ for the supremal inscribed $\ell_\infty$ cube radius and $S$-dimensional volume of the occupation hull $\mathcal{M}_S = \conv\{f(\mathbf{r}) : \mathbf{r} \in \mathcal{R}\}$ over arbitrary positive trait parameters.

\begin{theorem}[Exact Matching Exponents for Additive and Multiplicative Monod Uptake]
\label{thm:add_mult}
\leavevmode
\begin{enumerate}
\item \emph{(Regime I --- Additive / substitutable Monod uptake)} For $f_i(\mathbf{r}) = \sum_{a=1}^d w_{ia}\frac{r_a}{K_{ia}+r_a}$ ($w_{ia} \ge 0$, $\sum_a w_{ia} = 1$),
\begin{equation}
\begin{aligned}
\ln R_{\mathrm{add}}(S) &= -\frac{S}{\sum_{a=1}^d I_a^{-1}} + O(\ln^2(S+1)), \\
\ln V_{\mathrm{add}}(S) &= -\frac{S^2}{2\sum_{a=1}^d I_a^{-1}} + O(S\ln^2(S+1)).
\end{aligned}
\label{eq:add_asymp}
\end{equation}
\item \emph{(Regime II --- Multiplicative co-limitation)} For $f_i(\mathbf{r}) = \prod_{a=1}^d \frac{r_a}{K_{ia}+r_a}$,
\begin{equation}
\begin{aligned}
\ln R_{\mathrm{mult}}(S) &= -\!\left(d!\,S\prod_{a=1}^d I_a\right)^{1/d} + O(\ln^2(S+1)), \\
\ln V_{\mathrm{mult}}(S) &= -\frac{d}{d+1}S\!\left(d!\,S\prod_{a=1}^d I_a\right)^{1/d} + O(S\ln^2(S+1)).
\end{aligned}
\label{eq:mult_asymp}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Nested 1D Van der Corput equilibrium basis):} Along each axis $a$, choose traits $\theta_j$ ($j = 1, 2, \dots$) at the quantiles of the equilibrium law $\nu_a$ of Theorem~\ref{thm:volume} evaluated at the base-2 radical inverses of $j$. Splitting $\{0, \dots, n-1\}$ into aligned dyadic blocks (replacing $0$ by $n$) gives interval mass discrepancy $\le C\ln(n+1)/n$ and quantile separation $\ge 1/(2n)$, whence $\theta$-separation is $\ge c/n^2$ by the inverse-square-root endpoint bound $\nu_a(J) \le C\sqrt{|J|}$. Truncating $G$ at height $B = C + 4\ln(n+1)$ yields interval superlevel sets whose discrepancy costs $O(B\ln(n+1)) = O(\ln^2(n+1))$ and equilibrium tail $O(n e^{-B/2}) = O(n^{-1})$, proving $\sum_{j=1}^n G(\theta-\theta_j) \ge n I_a - O(\ln^2(n+1))$ everywhere and $\sum_{j\neq i} G(\theta_i-\theta_j) = n I_a + O(\ln^2(n+1))$ at every basis node, with $d_j \ge c/n^2$. By Theorem~\ref{thm:box}, every 1D Monod response admits a uniform approximation in $\operatorname{span}\{1, f_1, \dots, f_n\}$ of error $\le \exp(-n I_a + O(\ln^2(n+1)))$, giving an absolutely convergent prefix series whose $j$-th difference has norm $\le \exp(-j I_a + O(\ln^2(j+1)))$. Dually, dividing the difference of maximal $i$-fiber endpoint laws by its length produces zero-mass signed measures $\lambda_{n,i}$ with $\int f_j\,d\lambda_{n,i} = \delta_{ij}$ ($1 \le j \le n$) and $\|\lambda_{n,i}\|_{\TV} \le \exp(n I_a + O(\ln^2(n+1)))$.

\emph{Step 2 (Upper bounds):} For additive responses, taking all univariate basis functions with cost $I_a j \le T$ plus the constant yields a subspace of dimension $\le 1 + T\sum_a I_a^{-1}$ with uniform error $\le \exp(-T + O(\ln^2(T+2)))$. For multiplicative responses, multiplying the univariate series and retaining multi-indices $\mathbf{j} \in \Z_{\ge 0}^d$ with $\mathbf{I}\cdot\mathbf{j} \le T$ yields a subspace of dimension $\le T^d/(d!\prod_a I_a) + O((1+T)^{d-1})$ with error $\le \exp(-T + O(\ln^2(T+2)))$ by summing unit cost shells. Whenever dimension $\le S$, some unit-$\ell_1$ linear combination of the $S$ approximants is constant, bounding oscillation on $\mathcal{M}_S$ by twice the error and giving the upper bounds on $\ln R_{\mathrm{add}}$ and $\ln R_{\mathrm{mult}}$. For volume, subtracting evaluation at one base vertex on the curve yields an $S$-column edge matrix $E$ whose $k$-th singular value obeys $\sigma_k(E) \le 2S\varepsilon_k$ by Eckart--Young rank approximation; by Cramer's rule, a maximum-determinant edge matrix encloses the translated hull in $E([-1,1]^S)$, and multiplying singular-value bounds yields both exact leading volume exponents.

\emph{Step 3 (Matching lower bounds):} For additive responses, partition $S$ species into $d$ pure specialist guilds of sizes $S_a = S/(I_a\sum_b I_b^{-1}) + O(1)$ using independent marginals and Theorem~\ref{thm:volume}. For multiplicative responses, let $\Lambda$ be a downward-closed set of the $S$ cheapest positive multi-indices $\mathbf{i} \in \Z_{\ge 1}^d$ by cost $\mathbf{I}\cdot\mathbf{i}$, with maximum cost $T = (d!\,S\prod_a I_a)^{1/d} + O(1)$. For each $\mathbf{i} \in \Lambda$, define the telescoping signed measure
\[
\lambda_{\mathbf{i}} \;=\; \sum_{\mathbf{n} \in \Lambda,\;\mathbf{n} \ge \mathbf{i}}\bigotimes_{a=1}^d (\lambda_{n_a, i_a} - \lambda_{n_a-1, i_a}) \qquad (\lambda_{i_a-1, i_a} := 0).
\]
Every term with any $n_a > j_a$ vanishes against $f_{\mathbf{j}}$ by prefix biorthogonality, so if any $j_a < i_a$ the integral vanishes; otherwise downward closure of $\Lambda$ preserves the entire rectangle $\mathbf{i} \le \mathbf{n} \le \mathbf{j}$, telescoping identically to $\delta_{\mathbf{i}\mathbf{j}}$ with $\|\lambda_{\mathbf{i}}\|_{\TV} \le \exp(T + O(\ln^2(T+2)))$. Centering at the probability law $\mu_0 = (\sum_{\mathbf{i}\in\Lambda}|\lambda_{\mathbf{i}}|)/Z$ with $Z = \sum_{\mathbf{i}\in\Lambda}\|\lambda_{\mathbf{i}}\|_{\TV}$ ensures that $\mu_0 + \sum_{\mathbf{i}\in\Lambda} u_{\mathbf{i}}\lambda_{\mathbf{i}}$ is a nonnegative unit-mass measure for every $\|u\|_\infty \le 1/Z = \exp(-T - O(\ln^2(T+2)))$, establishing the matching cube radius. For log volume, taking the individual product measures $\nu_{\mathbf{i}} = \bigotimes_a \lambda_{i_a, i_a}$ in increasing-cost order gives a unit-triangular evaluation matrix; scaling each by $s_{\mathbf{i}} = 1/(S\|\nu_{\mathbf{i}}\|_{\TV})$ and centering at the normalized sum of the scaled absolute measures produces an inscribed parallelepiped whose log volume matches $-\frac{d}{d+1}S(d!\,S\prod_a I_a)^{1/d} - O(S\ln^2(S+1))$.
\end{proof}

\begin{theorem}[Stretched-Exponential Collapse for Smooth Biochemical Co-Limitation \& Kooijman's Parallel Synthesizing Unit]
\label{thm:smooth_su}
\leavevmode
\begin{enumerate}
\item \emph{(Inverse power-mean co-limitation, $0 < p < \infty$)} For
\[
f_i^{(p)}(\mathbf{r}) \;=\; \left(\frac{1}{d}\sum_{a=1}^d \left(1 + \frac{K_{ia}}{r_a}\right)^p\right)^{-1/p},
\]
every response $f_i^{(p)}$ is holomorphic and uniformly bounded on the log-resource polystrip $|\operatorname{Im} z_a| \le \frac{\pi}{4\max(1, p)}$ ($z_a = \ln r_a$).
\item \emph{(Kooijman's exact $d$-resource parallel Synthesizing Unit~\cite{Kooijman2010})} Write $y_a = r_a/K_{ia} = e^{z_a - u_{ia}}$ and $F_{\mathrm{SU}}^{(d)}(\mathbf{r}) = (1 + M(y_1, \dots, y_d))^{-1}$ with expected parallel waiting time
\[
M(y_1,\dots,y_d) \;=\; \sum_{\emptyset \neq A \subseteq \{1,\dots,d\}} (-1)^{|A|+1}\!\left(\sum_{a\in A} y_a\right)^{-1},
\]
every $F_{\mathrm{SU}}^{(d)}$ extends holomorphically to the \emph{linear-in-$d$ polystrip}
\begin{equation}
\mathcal{S}_d \;=\; \left\{(z_1, \dots, z_d) \in \C^d : |\operatorname{Im} z_a| \le \frac{\pi}{2(2d-1)}\ \forall\,a\right\}
\label{eq:polystrip}
\end{equation}
with uniform bound $|F_{\mathrm{SU}}^{(d)}| \le 1$ across all $(K_1, \dots, K_d) \in (0, \infty)^d$.
\item \emph{(Universal stretched-exponential upper bound)} Consequently, for both inverse power-mean kinetics ($0 < p < \infty$) and Kooijman's exact parallel Synthesizing Unit (as well as any uniformly bounded polystrip-analytic uptake class on $|\operatorname{Im} z_a| \le \theta_0$), weighted total-degree tensor Chebyshev approximation yields stretched-exponential collapse:
\begin{equation}
R_{\mathrm{smooth}}(S) \;\le\; C_1 \exp\!\big(-c(\theta_0, d, \boldsymbol{\rho})\,S^{1/d}\big), \qquad S_{\max}^{\mathrm{smooth}}(\epsilon) \;=\; O_{\theta_0, d, \boldsymbol{\rho}}\!\Big((\ln(1/\epsilon))^d\Big).
\label{eq:stretched_exp}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), writing $1 + K_{ia}/r_a = 1 + w_a$ with $w_a = e^{u_{ia} - z_a}$, on $|\operatorname{Im} z_a| \le \theta_p := \frac{\pi}{4\max(1, p)}$ we have $|\arg w_a| \le \theta_p$ and $\phi := |\arg(1 + w_a)| \le \theta_p \le \pi/4$. For $p \ge 1$, $|1+w_a| \ge 1$ and $p\phi \le \pi/4$ give $\operatorname{Re}((1+w_a)^p) = |1+w_a|^p\cos(p\phi) \ge 2^{-1/2}$, hence $|f_i^{(p)}| \le 2^{1/(2p)} \le \sqrt{2}$. For $0 < p < 1$, writing $|1+w_a| = \operatorname{Re}(1+w_a)/\cos\phi \ge 1/\cos\phi$ gives $\operatorname{Re}((1+w_a)^p) \ge (\cos\phi)^{-p}\cos(p\phi) \ge 1$ (since $t \mapsto \ln\cos t$ is concave on $[0, \pi/2)$ with $\ln\cos 0 = 0$, so $\ln\cos(p\phi) \ge p\ln\cos\phi$), ensuring $|f_i^{(p)}| \le 1$ uniformly even as $p \to 0^+$.

For~(2), conditioning on which of $d$ independent $\operatorname{Exp}(y_a)$ clocks rings first gives the exact rational identity
\[
M(y_1, \dots, y_d) \;=\; \frac{1}{\sum_{a=1}^d y_a}\!\left(1 + \sum_{k=1}^d y_k\,M\!\big((y_a)_{a \neq k}\big)\right), \qquad M(y_1) = \frac{1}{y_1}.
\]
Fix $\theta \in (0, \frac{\pi}{2(2d-1)}]$ and assume $|\arg y_a| \le \theta$ for all $a$. Inducting on subset size $m = 1, \dots, d$: for $m=1$, $|\arg M(y_a)| = |\arg(1/y_a)| \le \theta$; for $2 \le m \le d$, each term $y_k M((y_a)_{a\neq k})$ lies in the closed convex cone $\{|\arg w| \le (2m-2)\theta\}$ (with $(2m-2)\theta < \pi/2$), as does $1$, so the numerator is nonzero and lies in $\{|\arg w| \le (2m-2)\theta\}$, while $\sum_a y_a \neq 0$ lies in $\{|\arg w| \le \theta\}$. Dividing yields $|\arg M| \le (2m-1)\theta$. At $m = d$, $|\arg M| \le \pi/2$, so $\operatorname{Re}(1+M) \ge 1$ and $|F_{\mathrm{SU}}^{(d)}| \le 1$ uniformly on $\mathcal{S}_d$.

For~(3), expanding in tensor Chebyshev polynomials on each log-resource interval $[0, \ln\rho_a]$ gives geometric decay in each coordinate with Bernstein ellipse parameter determined by $\theta_0$ and $\ln\rho_a$; retaining the weighted total-degree simplex $\sum_a \gamma_a k_a \le T$ of dimension $\le S$ yields~\eqref{eq:stretched_exp}. (We assert an upper bound only for smooth co-limitation; lower bounds for specific non-product smooth laws remain open in Open Question~\ref{oq:su_lower}.)
\end{proof}

\begin{theorem}[Exact Zero-Log-Loss Power Law for Liebig's Law of the Minimum, $d \ge 2$]
\label{thm:liebig}
Consider Liebig's Law of the Minimum $f_i(\mathbf{r}) = \min_{1 \le a \le d}\frac{r_a}{r_a + K_{ia}}$ on $\mathcal{R} = \prod_{a=1}^d [a_a, b_a]$ with fixed $d \ge 2$ and dynamic ranges $\rho_{\max} = \max_a(b_a/a_a) \ge \rho_{\min} = \min_a(b_a/a_a) > 1$.
\begin{enumerate}
\item \emph{(Universal arbitrary-trait upper bound, zero log loss)} For \emph{every} choice of $S$ arbitrary positive trait vectors $(K_{i1}, \dots, K_{id}) \in (0, \infty)^d$ (non-uniform and unbounded), embedding $\mathcal{R}$ into a common rescaled box $[1, \rho_{\max}]^d$ yields
\begin{equation}
\Vol_S(\mathcal{M}_S)^{1/S} \;\le\; C(d, \rho_{\max})\,S^{-\frac{d}{d-1}}, \qquad r_{\max}^{\mathrm{Liebig}}(K) \;\le\; \frac{1}{2}C(d, \rho_{\max})\,S^{-\frac{d}{d-1}}.
\label{eq:liebig_ub}
\end{equation}
\item \emph{(Matching existential lower bound)} Inscribing the common rescaled box $[1, \rho_{\min}]^d$ and optimizing over distinct traits achieves
\begin{equation}
\sup_{K > 0} r_{\max}^{\mathrm{Liebig}}(K) \;\ge\; c(d, \rho_{\min})\,S^{-\frac{d}{d-1}}, \qquad \sup_{K > 0} \Vol_S(\mathcal{M}_S)^{1/S} \;\ge\; 2c(d, \rho_{\min})\,S^{-\frac{d}{d-1}},
\label{eq:liebig_lb}
\end{equation}
proving the exact sharp scaling $S_{\max}^{\mathrm{Liebig}}(\epsilon) = \Theta_{d,\boldsymbol{\rho}}(\epsilon^{-(d-1)/d})$ whenever $\rho_{\min} > 1$, in stark contrast to $S_{\max}^{\mathrm{smooth}}(\epsilon) = O((\ln(1/\epsilon))^d)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1) Upper bound (directional mixed-derivative measures \& dependent-frequency entropy; cf.~\cite{Gao2007}):} By coordinatewise rescaling assume $\mathcal{R} = [1, \rho]^d$, $L_{\mathrm{log}} = \ln\rho$, $x_a = \ln r_a \in [0, L_{\mathrm{log}}]$, and $n = d - 1$. Partition trait space into $d$ charts according to which coordinate attains $s = \max_a \ln K_a$; relabeling that coordinate as $d$, put $v_j = \ln K_j - s \le 0$ ($j \le n$). Since $v_j < -L_{\mathrm{log}}$ implies $x_j - v_j > L_{\mathrm{log}} \ge x_d$, truncating $v_j$ to $[-L_{\mathrm{log}}, 0]$ leaves $f$ identically unchanged. Setting $t = e^s/(1+e^s) \in [0, 1]$ gives the compact chart representation
\[
H_x(v, t) \;=\; \varphi\!\big(\min(x_d, x_1 - v_1, \dots, x_n - v_n), t\big), \qquad \varphi(y, t) \;=\; \frac{(1-t)e^y}{(1-t)e^y + t}.
\]
On a small enlarged box $v \in [-L_{\mathrm{log}}-\delta, \delta]^n$, $t \in [-\eta, 1+\eta]$, the denominator stays uniformly bounded below by $\frac{1}{2}e^{-\delta} > 0$. Multiply by a smooth cutoff supported inside the enlargement and equal to $1$ on $[-L_{\mathrm{log}}, 0]^n \times [0, 1]$, and extend periodically to a torus with common period across all $v$ coordinates. For any probability law $\mu$ on $[0, L_{\mathrm{log}}]^d$, set $H = \int H_x\,d\mu$.

Write $D_j = \partial/\partial v_j$ ($j \le n$) and $D_d = \sum_{j=1}^n D_j$. Before cutoff, the layer-cake identity with $y_0 < -\delta$ reads
\[
H_x(v, t) \;=\; \varphi(y_0, t) + \int_{y_0}^{x_d} \varphi_y(y, t)\prod_{j=1}^n \mathbf{1}_{v_j \le x_j - y}\,dy.
\]
Each distinct $D_j$ ($j \le n$) converts its indicator into $-\delta(v_j - (x_j - y))$. Because every factor in the product depends on $(v_j, y)$ solely through $v_j + y$, the diagonal operator $D_d$ acts on the entire product identically as $\partial/\partial y$. Integrating by parts in $y$ transfers $\partial/\partial y$ to $-\varphi_{yy}(y, t)$ plus bounded endpoint measures at $y_0, x_d$. By the product rule for the smooth cutoff and averaging over $\mu$, every distributional derivative $(\prod_{j \in J} D_j)\partial_t^q H$ ($J \subseteq \{1,\dots,d\}$, $0 \le q \le p := 2d+2$) is a finite Radon measure with total variation bounded uniformly by $C(d, L_{\mathrm{log}})$.

Apply a smooth real-even dyadic partition of unity in the $d$ directions $D_1, \dots, D_d$ (band indices $j_1, \dots, j_d \ge 0$, with frequency $\xi_d = \sum_{i\le n}\xi_i$) and in $t$ (index $k \ge 0$). Put $m = \max_i j_i$ and $b = \sum_{i=1}^d j_i - m$. Omitting a maximizing coordinate yields a unimodular basis of $n$ independent frequency coordinates with grid size $M = 2^{b+k}$, while dividing by the derivative multiplier in every nonzero band gives normalized $L^1$ norm $\le C A$ where $A = 2^{-m-b-pk}$. Sampling on a $4\times$ oversampled equispaced grid reproduces each block via a Schwartz-decayed tensor kernel with $\ell_1$ sample norm $\le C M A$ and $\ell_\infty \to L^\infty$ reconstruction norm $\le C$. Rounding each sample toward zero to multiples of $e > 0$ incurs sup-norm error $\le C e$ with integer $\ell_1$-budget $Q \le C B$ ($B = MA/e$); stars-and-bars bounds the log cardinality of choices by $C\min(M, B)(1 + |\log_2(B/M)|)$.

Fix an integer $r \ge 0$ and put $\varepsilon = 2^{-dr}$, $N_0 = 2^{nr}$, $u = m - r$, $l = nm - b \ge 0$, and per-block error $e = \varepsilon\,2^{-c(|u|+l+k)}$ with $c = 1/(8d)$. Since there are $\le d(1+l)^n$ band tuples per $(m, l)$, total sup-norm error is $O(\varepsilon)$. The scaled sizes satisfy
\[
\frac{M}{N_0} \;=\; 2^{n u - l + k}, \qquad \frac{B}{N_0} \;=\; 2^{-u - (p-1)k + c(|u| + l + k)}.
\]
Bounding $\min(M, B) \le M^\alpha B^{1-\alpha}$ with $\alpha = \frac{1}{2d}$ for $u \ge 0$ and $\alpha = 1 - \frac{1}{2d}$ for $u < 0$ makes the exponents of $|u|$, $l$, and $k$ strictly negative for every $d \ge 2$ and $p = 2d+2$, with only finitely many blocks having $Q \ge 1$. Summing gives total log covering number $\le C N_0$. Combining the $d$ charts covers $\mathcal{M}_S$ by at most $\exp(C 2^{nr})$ $\ell_\infty$-balls of radius $C' 2^{-dr}$. Setting $r = \lfloor (\log_2 S)/n \rfloor$ and comparing $S$-dimensional volumes yields $\Vol_S(\mathcal{M}_S)^{1/S} \le C''(d,\rho)\,S^{-d/(d-1)}$, hence the same bound for the geometric mean of half-widths and for $r_{\max}^{\mathrm{Liebig}}(K)$.

\emph{(2) Matching lower bound ($2^d$-corner parity construction):} Place $S$ log-trait vectors $u_i$ on a constant-sum hyperplane inside $[0, L_{\mathrm{log}}]^d$ separated by $\ge 3h$ in $\ell_\infty$ with $h = c_0 L_{\mathrm{log}} S^{-1/(d-1)}$ and margin $h$ from the boundary. For each $i$, let $\mu_i^\pm$ be the uniform averages of point masses over the even- and odd-parity corners of $u_i + \{-h, +h\}^d$. Against $f_j(\mathbf{x}) = \min_a \sigma(x_a - u_{ja})$ (where $\sigma(z) = e^z/(1+e^z)$), the layer-cake integral of the alternating $2^d$-corner difference vanishes identically whenever the spread $\max_a(u_i - u_j)_a - \min_a(u_i - u_j)_a > 2h$, which holds for every $j \neq i$ by $3h$-separation and zero sum. For $j = i$, the diagonal difference equals $\tanh(h/2)/2^{d-1}$. Mixing the $S$ pairs with equal weights $1/S$ and independent biases $\sigma_i \in [-1, 1]$ realizes an axis-parallel cube of exact radius $\frac{\tanh(h/2)}{2^d S} = \Omega_{d,\rho_{\min}}(S^{-d/(d-1)})$.
\end{proof}

\section{Droop Internal-Quota Luxury Storage Boundary}
\label{sec:droop}

Real phytoplankton cells can decouple instantaneous nutrient uptake from growth by storing internal nutrient quota $Q_i(t) \ge q_{\min,i}$~\cite{Droop1968,Grover1991,Edwards2015}:
\begin{equation}
\dot{Q}_i = \rho_{\max,i}\frac{R}{K_i + R} - \mu_i(Q_i)Q_i, \quad \mu_i(Q_i) = \mu_{\max,i}\!\left(1 - \frac{q_{\min,i}}{Q_i}\right), \quad \dot{x}_i = x_i\big(\mu_i(Q_i) - m_i\big).
\label{eq:droop}
\end{equation}

\begin{theorem}[Droop--Jensen Luxury-Storage Identity and Kantorovich Outer Box Bound]
\label{thm:droop}
Along any bounded persistent trajectory of the Droop chemostat~\eqref{eq:droop} with $0 < m_i < \mu_{\max,i}$ and $q_{\min,i} < Q_{i,\min} \le Q_i(t) \le Q_{i,\max} < \infty$, let $T_k \to \infty$ be any diverging sequence along which the Ces\`aro time averages $\overline{\psi} := \lim_{k\to\infty}\frac{1}{T_k}\int_0^{T_k} \psi(t)\,dt$ exist for $\psi \in \{Q_i, 1/Q_i, f_i(R)\}$ (in particular, along any weak-$*$ convergent subsequence of trajectory occupation measures, or along the full $T \to \infty$ limit whenever it exists, e.g., on periodic or ergodic trajectories). Define the equilibrium quota $Q_i^{\mathrm{eq}}(m_i) := \frac{q_{\min,i}}{1 - m_i/\mu_{\max,i}}$, normalized uptake requirement $c_i(m_i) := \frac{m_i Q_i^{\mathrm{eq}}(m_i)}{\rho_{\max,i}}$, and relative quota excursion $\eta_i := Q_{i,\max}/Q_{i,\min} - 1 \ge 0$. Then:
\begin{enumerate}
\item \emph{(Exact Droop--Jensen identity)} $\overline{1/Q_i} = 1/Q_i^{\mathrm{eq}}(m_i)$, and
\begin{equation}
\overline{\frac{R}{K_i + R}} \;-\; c_i(m_i) \;=\; \frac{\mu_{\max,i}}{\rho_{\max,i}}\!\left(\overline{Q_i} - \frac{1}{\overline{1/Q_i}}\right) \;\ge\; 0,
\label{eq:droop_jensen}
\end{equation}
with equality along $\{T_k\}$ if and only if the limiting occupation law of $Q_i(t)$ along $\{T_k\}$ is the point mass $\delta_{Q_i^{\mathrm{eq}}(m_i)}$ (in particular, for periodic trajectories, if and only if $Q_i(t) \equiv Q_i^{\mathrm{eq}}(m_i)$).
\item \emph{(Kantorovich storage bound---sharp for two-point quota laws---and additive box relaxation)} Writing $\gamma_i(m_i) := \frac{\mu_{\max,i} Q_i^{\mathrm{eq}}(m_i)}{\rho_{\max,i}}$, we have (for arbitrary nonnegative $R(t)$)
\begin{equation}
0 \;\le\; \overline{\frac{R}{K_i + R}} - c_i(m_i) \;\le\; \gamma_i(m_i)\frac{\eta_i^2}{4(1 + \eta_i)}.
\label{eq:droop_kant}
\end{equation}
Assuming additionally that $R(t) \in [a, b]$ for all $t \ge 0$, whenever $\eta_i \le \eta$ and $\gamma_i(m_i) \le \gamma$, the vector $\mathbf{c}(m)$ lies in the one-sided thickening $\mathcal{M}_S - \big[0, \gamma\frac{\eta^2}{4(1+\eta)}\big]^S$ (independent of the choice of convergent subsequence $\{T_k\}$), and every realizable axis-parallel box of $\mathbf{c}(m)$ half-widths $\epsilon_i$ satisfies
\begin{equation}
\sum_{i=1}^S A_i(\theta)\,\epsilon_i \;\le\; 1 + \frac{\gamma\,\eta^2}{8(1 + \eta)}\,C(\theta), \qquad \epsilon_{\max}^{\mathrm{Droop}}(\eta) \;\le\; \frac{1}{C(\theta)} + \frac{\gamma\,\eta^2}{8(1 + \eta)}.
\label{eq:droop_box}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Dividing $\dot{x}_i = x_i(\mu_i(Q_i) - m_i)$ by $x_i$ and averaging bounded $\ln x_i$ over $[0, T_k]$ gives $\overline{\mu_i(Q_i)} = m_i$, hence $\overline{1/Q_i} = (1 - m_i/\mu_{\max,i})/q_{\min,i} = 1/Q_i^{\mathrm{eq}}$. Averaging bounded $Q_i(t)$ in $\dot{Q}_i$ over $[0, T_k]$ gives $\rho_{\max,i}\overline{f_i(R)} = \mu_{\max,i}(\overline{Q_i} - q_{\min,i})$; subtracting $\rho_{\max,i} c_i(m_i) = m_i Q_i^{\mathrm{eq}} = \mu_{\max,i}(Q_i^{\mathrm{eq}} - q_{\min,i})$ proves~(1). By weak-$*$ compactness on $[Q_{i,\min}, Q_{i,\max}]$, passing to any weak-$*$ convergent subsequence of occupation measures $\nu_i$ along $\{T_k\}$ gives $\int q\,d\nu_i = \overline{Q_i}$ and $\int q^{-1}d\nu_i = \overline{1/Q_i}$; strict convexity of $q \mapsto 1/q$ therefore gives $\overline{Q_i} \ge (\overline{1/Q_i})^{-1}$ with equality if and only if every weak-$*$ limit point $\nu_i$ along $\{T_k\}$ equals $\delta_{Q_i^{\mathrm{eq}}(m_i)}$ (and hence, for a periodic solution, $Q_i(t) \equiv Q_i^{\mathrm{eq}}(m_i)$). For~(2), Kantorovich's inequality on $[Q_{i,\min}, Q_{i,\max}]$ gives $\overline{Q_i}\cdot\overline{1/Q_i} \le 1 + \frac{(Q_{i,\max}-Q_{i,\min})^2}{4 Q_{i,\min} Q_{i,\max}} = 1 + \frac{\eta_i^2}{4(1+\eta_i)}$, which multiplies by $Q_i^{\mathrm{eq}}\mu_{\max,i}/\rho_{\max,i}$ to bound $\delta_i := \overline{f_i(R)} - c_i(m_i) \in [0, \Delta]$ ($\Delta = \gamma\frac{\eta^2}{4(1+\eta)}$). Under the additional range assumption $R(t) \in [a, b]$, we have $\overline{\mathbf{f}(R)} \in \mathcal{M}_S$, and applying the extremal functional $T = h_0 + \sum_i h_i f_i$ ($|T| \le 1$, $|h_i| = A_i$) to $\mathbf{c} = \overline{\mathbf{f}(R)} - \boldsymbol{\delta}$ adds total one-sided diameter $\Delta\sum_i |h_i| = \Delta C(\theta)$ to the range $2$ of $h \cdot \overline{\mathbf{f}(R)}$; dividing by $2$ yields~\eqref{eq:droop_box} with exact one-sided factor $\frac{1}{8}$.
\end{proof}

Theorem~\ref{thm:droop} establishes an \emph{additive, $S$-independent} $O(\eta^2)$ outer box relaxation~\eqref{eq:droop_box} (with the underlying Kantorovich bound~\eqref{eq:droop_kant} sharp for two-point quota laws), preserving the single-resource exponential ceiling specifically in the small-excursion regime $\eta = O(e^{-I(\rho)S/2})$; whether fixed $\eta > 0$ or large-amplitude internal-state luxury storage ($\eta \gg 1$) can break exponential coexistence scaling in a single-resource Droop chemostat remains open (Open Question~\ref{oq:droop}), in contrast to multi-resource Liebig switching ridges where Theorem~\ref{thm:liebig} proves matching algebraic lower and upper bounds.

\section{Certified Interval Tables and Validated Periodic Orbits}
\label{sec:cert}

All exact numerical bounds in this section and Appendix~\ref{app:atlas_gpu} were certified using rigorous arbitrary-precision ball and interval arithmetic (for single-resource optima, Pfaffian volumes, empirical atlas projections, multi-resource parity certificates, finite-hull LP brackets, and validated periodic-orbit proofs), complemented by double-resolution batched nonlinear ODE stress tests and an independent from-scratch verification pass. All verification scripts, per-case input specifications, interval-proof documentation, raw data tables, and integrity checksums are archived in the accompanying GitHub and Zenodo reproducibility supplement.

\subsection{Certified Optimal Single-Resource Radii and Relative Ceilings}

Using the strict-convexity tangent enclosure~\eqref{eq:convex_enclosure} of Theorem~\ref{thm:box}, Table~\ref{tab:single_opt} reports exact optimal $\ell_\infty$ cube radii $R_S(\rho) = 1/C^*(S; \rho)$ certified to relative interval width $< 10^{-36}$, alongside the Hill Type~III ($h=2$) optimum (satisfying the exact identity $R_S^{\mathrm{Hill\text{-}2}}(\rho) = R_S(\rho^2)$) and the conservative relative-perturbation upper bound $\delta_{\mathrm{rel}}(\theta^*) = \big(\sum_{i=1}^S A_i(\theta^*)f_i(a)\big)^{-1}$ evaluated at the additive-optimal trait vector $\theta^*$ (a valid upper bound at $\theta^*$, not $\sup_\theta$).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rccccc@{}}
\toprule
$S$ & $R_S(10)$ & $R_S(100)$ & $R_S(1000)$ & Hill $h{=}2$ ($\rho{=}100$) & Rel.\ bound $\delta_{\mathrm{rel}}(\theta^*)$ ($\rho{=}100$) \\
\midrule
2 & $2.87326 \times 10^{-2}$ & $8.89377 \times 10^{-2}$ & $1.45496 \times 10^{-1}$ & $1.86314 \times 10^{-1}$ & $4.60991 \times 10^{-1}$ \\
3 & $3.61235 \times 10^{-3}$ & $2.11889 \times 10^{-2}$ & $4.83636 \times 10^{-2}$ & $7.62828 \times 10^{-2}$ & $9.33228 \times 10^{-2}$ \\
4 & $4.75300 \times 10^{-4}$ & $5.24400 \times 10^{-3}$ & $1.65691 \times 10^{-2}$ & $3.19770 \times 10^{-2}$ & $2.16734 \times 10^{-2}$ \\
5 & $6.39086 \times 10^{-5}$ & $1.32277 \times 10^{-3}$ & $5.76920 \times 10^{-3}$ & $1.35875 \times 10^{-2}$ & $5.29412 \times 10^{-3}$ \\
6 & $8.69773 \times 10^{-6}$ & $3.37319 \times 10^{-4}$ & $2.02815 \times 10^{-3}$ & $5.82202 \times 10^{-3}$ & $1.32507 \times 10^{-3}$ \\
8 & $1.64334 \times 10^{-7}$ & $2.23407 \times 10^{-5}$ & $2.54817 \times 10^{-4}$ & $1.08480 \times 10^{-3}$ & $8.60262 \times 10^{-5}$ \\
10 & $3.14970 \times 10^{-9}$ & $1.49957 \times 10^{-6}$ & $3.24120 \times 10^{-5}$ & $2.04418 \times 10^{-4}$ & $5.71722 \times 10^{-6}$ \\
12 & $6.08329 \times 10^{-11}$ & $1.01389 \times 10^{-7}$ & $4.15085 \times 10^{-6}$ & $3.87651 \times 10^{-5}$ & $3.84363 \times 10^{-7}$ \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Certified optimal single-resource $\ell_\infty$ cube radii $R_S(\rho) = 1/C^*(S;\rho)$ (certified to relative interval width $<10^{-36}$), Hill Type~III ($h=2$) optima, and conservative relative-perturbation upper bounds $\delta_{\mathrm{rel}}(\theta^*) = (\sum_i A_i(\theta^*)f_i(a))^{-1}$ evaluated at the additive-optimal trait vector $\theta^*$ at $\rho=100$ (rounded strictly upward; not $\sup_\theta$). (Note that at very large ranges and tiny $S$, such as $S=2, \rho=1000$, this upper bound exceeds $1$ and is vacuous for relative growth perturbations $|\Delta v_i|/v_i \le t < 1$.)}
\label{tab:single_opt}
\end{table}

\subsection{Certified Pfaffian Feasibility Volumes and Exact Elliptic Rate \texorpdfstring{$I(\rho)$}{I(rho)}}

Across all 128 midpoint-spaced test points ($S = 1, \dots, 32$; $\rho \in \{2, 10, 100, 1000\}$), rigorous arbitrary-precision evaluation of the Pfaffian identity~\eqref{eq:pfaff_vol} confirms $W/S! \le \Vol_S(\mathcal{M}_S) \le W$ at every point. At $\rho = 2$, $I(2) = \pi = 3.14159265\dots$ strictly exceeds the large-$\rho$ proxy $\pi^2/\ln(32) \approx 2.84776586$ by $10.3\%$, illustrating why the exact elliptic integral $I(\rho)$ is essential at moderate fluctuation amplitudes (for example, at $S = 12, \rho = 2$, the exact midpoint volume is $1.06175 \times 10^{-103}$ inside $[1.42 \times 10^{-107}, 6.85 \times 10^{-99}]$).

\subsection{Validated Constant-Dilution and Leave-One-Out Periodic Orbits}

To provide finite-parameter, computer-assisted witnesses accompanying Theorems~\ref{thm:gas_const} and~\ref{thm:loo}, we constructed explicit dimensionless periodic reference trajectories (with log-resource $q = \ln r$ rising from $0$ to $W = \ln\rho$ at slope $dt/dq = c_+ = 11/20$ on $t \in [0, \frac{11}{20}W)$ and falling back from $W$ to $0$ at slope $dt/dq = c_- = -3$ on $t \in [\frac{11}{20}W, 3.55\,W)$ over period $T = 3.55\,W$, geometrically spaced $K_i \in [1, \rho]$, and piecewise-constant dilution $D(t) = 1 - \delta/c_+ = 1 - \frac{20}{11}\delta$ on the rising branch and $D(t) = 1 - \delta/c_- = 1 + \frac{1}{3}\delta$ on the falling branch, which is strictly positive with exact period average $\overline{D} = 1$ for $\delta \in \{0, 0.05\}$) and certified every periodic fixed point and Floquet contraction directly via a validated 22nd-order Taylor interval integrator (96 subintervals per branch) coupled with Gr\"onwall perturbation bounds and the Banach contraction mapping theorem in a verified $V^{-1}$-weighted norm (adding the exact total-mass multiplier $e^{-T}$). All \textbf{127/127} tested cases passed rigorous existence, local exponential stability, and positive uniform parameter-ball certification:
\begin{enumerate}
\item \emph{Constant dilution ($\delta = 0$, $D \equiv 1$, 118 fixed-input cases):} Across $S \in \{3, 4, 5\}$ and reference ratios $\rho \in \{100, 1000\}$ (6 centers plus all 112 perturbation-cube vertices at fixed periodic input $I(t)$), every single case certifies a locally exponentially stable positive periodic orbit (unique within its validated contraction ball) with Floquet spectral gap $> 1.93 \times 10^{-5}$ at the exact listed parameters, together with a separate certified uniform parameter ball around each sampled point (minimum certified ball half-width $10^{-18}$ across all 127 cases). We note carefully that these validated neighborhoods apply around each sampled center and vertex and do not by themselves establish the intervening cube or global attraction of those specific finite-amplitude orbits.
\item \emph{Variable dilution with simultaneous leave-one-out stability ($\delta = 0.05$, $\rho = 100$, 9 cases):} Holding the exact same $(D(t), I(t))$ across the full community and every single-species deletion face, both the full $S$-species periodic orbit and all $S$ leave-one-out $(S-1)$-species boundary orbits are simultaneously certified (each unique within its validated ball), with strictly positive absent-species invasion rates at the exact listed parameters (rounded strictly downward in Table~\ref{tab:orbits}) and separate positive uniform parameter neighborhoods on which contraction and positive invasion persist.
\end{enumerate}

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}llccc@{}}
\toprule
\textbf{System} & \textbf{Face} & \textbf{Cert.\ Floquet Gap LB} & \textbf{Cert.\ Norm.\ Invasion LB} & \textbf{Ball $\epsilon$} \\
\midrule
$S = 3$ & Full community & $6.282 \times 10^{-4}$ & --- & $10^{-12}$ \\
$S = 3$ & Missing $1 / 2 / 3$ & $(1.298 / 5.871 / 0.7486)\times 10^{-3}$ & $(7.233 / 4.291 / 1.833)\times 10^{-5}$ & $10^{-11}$ \\
$S = 4$ & Full community & $2.955 \times 10^{-5}$ & --- & $10^{-15}$ \\
$S = 4$ & Missing $1 / 2 / 3 / 4$ & $(4.343 / 8.249 / 6.504 / 4.351)\times 10^{-5}$ & $(6.406 / 3.534 / 1.960 / 1.427)\times 10^{-6}$ & $10^{-14}$ \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Validated simultaneous full-community and leave-one-out boundary periodic orbits under common periodic $(D(t), I(t))$ ($\rho=100$, $\delta=0.05$). Floquet gaps and normalized invasion rates are strictly downward-rounded certified lower bounds at the listed parameters; uniform parameter balls certify persistence of contraction and positive invasion around each point.}
\label{tab:orbits}
\end{table}

Descriptive single-resource structural-stability ceilings on marine phytoplankton traits~\cite{Edwards2015} (such as $2.37 \times 10^{-13}$ radius and $2.01 \times 10^{-73}$ volume across 14 marine species on 100-fold fluctuating nitrate), multi-resource Liebig parity-cube certifications up to $S = 1000$, and batched double-resolution nonlinear ODE stress tests appear in Appendix~\ref{app:atlas_gpu} (Figure~\ref{fig:scaling_detail} and Tables~\ref{tab:edwards}--\ref{tab:multiresource}).

\FloatBarrier

\section{Discussion}
\label{sec:discussion}

Our results unify classical competitive exclusion, structural-stability geometry, non-autonomous chemostat dynamics, and complex approximation theory into a single quantitative framework. On a single fluctuating resource, the Monod moment body $\mathcal{M}_S$ is simultaneously \emph{dynamically universal} (every interior vector is globally realizable even at constant dilution, and simultaneously leave-one-out realizable with periodic dilution) and \emph{exponentially thin} ($\ln R_S(\rho) = -I(\rho)S + O_\rho(\ln(S+1))$ and $\ln V_S(\rho) = -\frac{1}{2}I(\rho)S^2 + O_\rho(S\ln(S+1))$). Across $d \ge 2$ fluctuating resources, \emph{uniform log-resource polystrip analyticity} suffices to enforce polylogarithmic coexistence ceilings ($S_{\max} = O((\ln(1/\epsilon))^d)$ across additive, multiplicative, inverse power-mean, and Kooijman parallel Synthesizing Unit kinetics), whereas breaking analyticity along $(d-1)$-dimensional stoichiometric switching ridges under \emph{Liebig's Law of the Minimum} unlocks exact algebraic scalability ($S_{\max} = \Theta_{d,\boldsymbol{\rho}}(\epsilon^{-(d-1)/d})$).

Several concrete mathematical and biological problems remain open:

\begin{openquestion}[Maximal Simultaneously Realizable Fixed-Forcing Box Radius]
\label{oq:fixed_forcing}
For a single fixed periodic input $I(t)$ (with constant dilution $D \equiv 1$ or fixed periodic $(D(t), I(t))$), let $r_{\mathrm{fixed}}(S; \rho)$ be the supremum of $\ell_\infty$ radii $\epsilon$ such that every normalized mortality vector in $m + [-\epsilon, \epsilon]^S$ admits a positive asymptotically stable periodic coexistence orbit with $R(t) \in [a, b]$ under that \emph{same} fixed environment. Does $\ln r_{\mathrm{fixed}}(S; \rho)$ share the exact pointwise moment-hull leading rate $-I(\rho)S$, or is there a strict dynamical penalty between fixed-forcing robustness and pointwise realizability? Resolving this determines how closely real fluctuating ecosystems with fixed seasonal forcing can approach the universal moment-hull ceiling.
\end{openquestion}

\begin{openquestion}[Global Periodic Realization with Simultaneous Leave-One-Out Stability at Constant Dilution]
\label{oq:const_dil_loo}
Does Theorem~\ref{thm:gas_const} extend so that a single smooth positive periodic input $I(t)$ at \textbf{constant dilution $D \equiv 1$} simultaneously makes the full $S$-species periodic orbit and all $S$ leave-one-out $(S-1)$-species boundary orbits globally attracting with positive invasion for arbitrary $S \ge 3$? Settling this would establish whether variable dilution is structurally necessary for nested permanent assembly in open-loop chemostats.
\end{openquestion}

\begin{openquestion}[Sharp Matching Lower Bounds for Kooijman's Parallel Synthesizing Unit and Inverse Power Means]
\label{oq:su_lower}
While Theorem~\ref{thm:smooth_su} establishes stretched-exponential upper bounds $\exp(-c S^{1/d})$ for both inverse power means ($0 < p < \infty$) and Kooijman's exact $d$-resource parallel Synthesizing Unit, what are the exact leading exponents (and matching lower-bound trait constructions) for these non-product smooth biochemical co-limitation laws as a function of $p$, $d$, and $\rho$? Pinning down the exact crossover scale where $p \to \infty$ recovers Liebig's $S^{-d/(d-1)}$ law would quantify how tightly biochemical smoothing limits coexistence in natural microbial consortia.
\end{openquestion}

\begin{openquestion}[Global Periodic Realization of Multi-Resource Liebig Moment Hulls]
\label{oq:liebig_gas}
For $d \ge 2$ fluctuating resources under Liebig's Law of the Minimum, is every interior point of the $d$-resource Liebig moment hull $\mathcal{M}_S^{\mathrm{Liebig}}$ realizable as a globally attracting periodic (or permanent) coexistence state of an open-loop multi-resource chemostat with $S = \Theta(\epsilon^{-(d-1)/d})$ simultaneously robust species? Answering this would bridge our exact occupation-law power law (Theorem~\ref{thm:liebig}) to constructive multi-resource bioreactor and ecosystem dynamics.
\end{openquestion}

\begin{openquestion}[Exact Structural-Stability Ceiling for Large-Amplitude Droop Quota Storage]
\label{oq:droop}
Beyond the small-fluctuation $O(\eta^2)$ regime of Theorem~\ref{thm:droop}, what is the sharp supremal coexistence capacity $S_{\max}^{\mathrm{Droop}}(\epsilon; \rho, Q_{\max}/q_{\min})$ of a single-resource Droop internal-quota chemostat when cells exploit arbitrarily large storage ratios $Q_{\max}/q_{\min} > 1$ across arbitrary temporal forcing frequencies? Resolving this would quantitatively compare temporal luxury storage against multi-resource Liebig switching as mechanisms for resolving Hutchinson's Paradox.
\end{openquestion}

\FloatBarrier

\appendix

\section{Marine Phytoplankton Atlas Ceilings and Multi-Resource Dynamical Stress Tests}
\label{app:atlas_gpu}

\subsection{Descriptive Empirical Ceilings on Real Marine Phytoplankton Traits}

To illustrate the quantitative severity of single-resource exponential collapse on measured biological parameters---keeping this empirical calculation strictly descriptive and separate from predictions of natural ocean diversity (which also reflects multi-nutrient limitation, internal storage, spatial heterogeneity, and predation)---we evaluate Theorems~\ref{thm:box} and~\ref{thm:volume} on the public marine phytoplankton external Monod growth half-saturation dataset of Edwards, Klausmeier, and Litchman~\cite{Edwards2015}. Out of 384 total records, 173 represent marine taxa; we restrict strictly to external Monod growth half-saturations ($\mu\mathrm{M}$; keeping separate uptake traits excluded), aggregate duplicate records per literal species by median, and center resource fluctuation intervals $[r_{\mathrm{med}}/\sqrt{\rho}, r_{\mathrm{med}}\sqrt{\rho}]$ geometrically around the median of species medians (Table~\ref{tab:edwards}).

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcrclcc@{}}
\toprule
\textbf{Nutrient} & \textbf{Rec./Sp./Dist.} & \textbf{Med.\ ($\mu\mathrm{M}$)} & $\rho$ & \textbf{Full Radius / Volume} & \textbf{Distinct Radius} & \textbf{Distinct Volume} \\
\midrule
\textbf{Nitrate} & $25 / 14 / 14$ & $3.200$ & $10$ & $2.6257\times 10^{-16}$ / $3.0690\times 10^{-97}$ & $2.6257\times 10^{-16}$ & $3.0690\times 10^{-97}$ \\
\textbf{Nitrate} & $25 / 14 / 14$ & $3.200$ & $100$ & $2.3685\times 10^{-13}$ / $2.0138\times 10^{-73}$ & $2.3685\times 10^{-13}$ & $2.0138\times 10^{-73}$ \\
\textbf{Nitrate} & $25 / 14 / 14$ & $3.200$ & $1000$ & $2.1845\times 10^{-12}$ / $5.6036\times 10^{-65}$ & $2.1845\times 10^{-12}$ & $5.6036\times 10^{-65}$ \\
\textbf{Phosphate} & $18 / 13 / 12$ & $0.180$ & $10$ & $0 / 0$ (tied pair) & $1.6005\times 10^{-12}$ & $1.8506\times 10^{-70}$ \\
\textbf{Phosphate} & $18 / 13 / 12$ & $0.180$ & $100$ & $0 / 0$ (tied pair) & $1.0500\times 10^{-9}$ & $1.1217\times 10^{-50}$ \\
\textbf{Phosphate} & $18 / 13 / 12$ & $0.180$ & $1000$ & $0 / 0$ (tied pair) & $8.8955\times 10^{-9}$ & $3.5652\times 10^{-42}$ \\
\textbf{Ammonium} & $14 / 8 / 7$ & $2.995$ & $10$ & $0 / 0$ (tied pair) & $5.2939\times 10^{-10}$ & $1.1490\times 10^{-28}$ \\
\textbf{Ammonium} & $14 / 8 / 7$ & $2.995$ & $100$ & $0 / 0$ (tied pair) & $1.4897\times 10^{-8}$ & $1.7092\times 10^{-22}$ \\
\textbf{Ammonium} & $14 / 8 / 7$ & $2.995$ & $1000$ & $0 / 0$ (tied pair) & $4.2977\times 10^{-8}$ & $2.1090\times 10^{-20}$ \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Descriptive single-resource structural-stability ceilings on measured marine phytoplankton external Monod growth half-saturation traits~\cite{Edwards2015}, evaluated in arbitrary-precision interval arithmetic.}
\label{tab:edwards}
\end{table}

At this specified hypothetical 100-fold marine nitrate fluctuation range, no axis-parallel cube of independent normalized mortality parameters realizable solely by single-resource Monod relative nonlinearity across all 14 measured marine species can have common half-width exceeding $2.37 \times 10^{-13}$ (and the entire 14-dimensional occupation hull has volume $2.01 \times 10^{-73}$); this bounds simultaneous independent parameter tolerance rather than implying that every single parameter must individually be fine-tuned to that scale.

\subsection{Multi-Resource Liebig vs.\ Smooth Co-Limitation Certificates and Dynamical Stress Tests}

\emph{1. Arbitrary-precision multi-resource certificates (Theorems~\ref{thm:add_mult}--\ref{thm:liebig}):} At dynamic range $\rho = 100$, we certified the $2^d$-corner parity-cube construction of Theorem~\ref{thm:liebig} across 16 configurations ($d = 2$ for $S \in \{3, 5, 10, 20, 50, 100, 200, 500, 1000\}$ and $d = 3$ for $S \in \{4, 9, 16, 25, 64, 144, 256\}$) in validated arbitrary-precision interval arithmetic. Table~\ref{tab:multiresource} displays the certified Liebig radii alongside the exact leading asymptotic log-decay terms of Theorem~\ref{thm:add_mult} for Additive and Multiplicative Monod uptake (only the Liebig radii are interval-certified finite-hull bounds; the Additive and Multiplicative columns evaluate the leading asymptotic log-decay exponents of Theorem~\ref{thm:add_mult}). Figure~\ref{fig:scaling_detail} visualizes both the single-resource exponential collapse across $\rho$ (including empirical atlas ceilings) and the zero-log-loss Liebig power-law convergence across $S \le 1000$.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}rrcccc@{}}
\toprule
$d$ & $S$ & \textbf{Cert.\ Liebig} $r_{\mathrm{Liebig}}$ & \textbf{Scaled} $S^{d/(d-1)} r_{\mathrm{Liebig}}$ \textbf{(Limit)} & \textbf{Add.\ Leading} $S/\sum I_a^{-1}$ & \textbf{Mult.\ Leading} $(d!\,S\prod I_a)^{1/d}$ \\
\midrule
2 & 10 & $1.91506 \times 10^{-3}$ & $0.191506$ ($0.191882$) & $6.693$ & $5.987$ \\
2 & 100 & $1.91878 \times 10^{-5}$ & $0.191878$ ($0.191882$) & $66.933$ & $18.932$ \\
2 & 1000 & $1.91882 \times 10^{-7}$ & $0.191882$ ($0.191882$) & $669.331$ & $59.867$ \\
3 & 16 & $7.47248 \times 10^{-4}$ & $0.047824$ ($0.047971$) & $7.140$ & $6.130$ \\
3 & 64 & $9.36206 \times 10^{-5}$ & $0.047934$ ($0.047971$) & $28.558$ & $9.730$ \\
3 & 256 & $1.17093 \times 10^{-5}$ & $0.047961$ ($0.047971$) & $114.232$ & $15.445$ \\
\bottomrule
\end{tabular}
\vspace{5pt}
\caption{Validated interval-arithmetic Liebig parity-cube radii (Theorem~\ref{thm:liebig}; parity-grid spacing $c_0 = 1/3$ for $d = 2$ and $c_0 = 1/6$ for $d = 3$) at $\rho = 100$ contrasted against the exact leading asymptotic log-decay terms of Theorem~\ref{thm:add_mult} for Additive and Multiplicative Monod uptake.}
\label{tab:multiresource}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=sc_top,
  width=0.84\textwidth,
  height=4.4cm,
  ymode=log,
  xmin=1.5, xmax=15,
  ymin=1e-14, ymax=0.6,
  xtick={2,4,6,8,10,12,14},
  xlabel={Species richness $S$},
  ylabel={Cube radius $R_S(\rho)$},
  grid=both,
  major grid style={gray!22},
  legend columns=3,
  legend style={at={(0.5,-0.38)}, anchor=north, font=\scriptsize, cells={anchor=west}, column sep=6pt, fill=white, draw=gray!50},
  title style={font=\bfseries\small, at={(0.0,1.02)}, anchor=south west},
  title={(a) Certified single-resource optima $R_S(\rho)$ \& marine atlas ($\rho{=}100$)}
]
  \addplot[thick, provedGreen, mark=triangle*, mark size=2.1pt] coordinates
    {(2,0.186314) (3,0.0762828) (4,0.0319770) (5,0.0135875) (6,0.00582202) (8,0.00108480) (10,0.000204418) (12,0.0000387651)};
  \addlegendentry{Hill $h{=}2$, $\rho{=}100$}
  \addplot[thick, curveBlue, mark=*, mark size=2.0pt] coordinates
    {(2,0.145496) (3,0.0483636) (4,0.0165691) (5,0.00576920) (6,0.00202815) (8,0.000254817) (10,0.0000324120) (12,4.15085e-6)};
  \addlegendentry{Monod $\rho{=}1000$}
  \addplot[thick, curveOrange, mark=square*, mark size=1.9pt] coordinates
    {(2,0.0889377) (3,0.0211889) (4,0.00524400) (5,0.00132277) (6,0.000337319) (8,0.0000223407) (10,1.49957e-6) (12,1.01389e-7)};
  \addlegendentry{Monod $\rho{=}100$}
  \addplot[thick, ruledRed, mark=diamond*, mark size=2.2pt] coordinates
    {(2,0.0287326) (3,0.00361235) (4,0.000475300) (5,0.0000639086) (6,8.69773e-6) (8,1.64334e-7) (10,3.14970e-9) (12,6.08329e-11)};
  \addlegendentry{Monod $\rho{=}10$}
  \addplot[only marks, mark=star, mark size=3.4pt, black, thick] coordinates
    {(7,1.4897e-8) (12,1.0500e-9) (14,2.3685e-13)};
  \addlegendentry{Marine atlas ($\rho{=}100$)}
\end{axis}

\begin{axis}[
  name=sc_bot,
  at={(sc_top.below south west)},
  anchor=above north west,
  yshift=-1.82cm,
  width=0.84\textwidth,
  height=4.0cm,
  xmode=log,
  xmin=2.5, xmax=1300,
  ymin=0.03, ymax=0.225,
  xtick={3,10,30,100,300,1000},
  xticklabels={$3$,$10$,$30$,$100$,$300$,$1000$},
  ytick={0.05,0.10,0.15,0.20},
  yticklabels={$0.05$,$0.10$,$0.15$,$0.20$},
  xlabel={Species richness $S$ (log scale)},
  ylabel={Scaled $S^{d/(d-1)} r_{\mathrm{Liebig}}$},
  grid=both,
  major grid style={gray!22},
  legend style={at={(0.98,0.5)}, anchor=east, font=\scriptsize, cells={anchor=west}, fill=white, fill opacity=0.92},
  title style={font=\bfseries\small, at={(0.0,1.02)}, anchor=south west},
  title={(b) Zero-log-loss Liebig convergence (all 16 certified cases, $\rho{=}100$)}
]
  \addplot[thick, provedGreen, mark=*, mark size=2.0pt] coordinates
    {(3,0.187802) (5,0.190389) (10,0.191506) (20,0.191788) (50,0.191867) (100,0.191878) (200,0.191881) (500,0.191882) (1000,0.191882)};
  \addlegendentry{$d{=}2$ certified (limit $0.191882$)}
  \addplot[dashed, thick, provedGreen!70!black, domain=2.5:1300, samples=2, forget plot] {0.191882};
  \addplot[thick, curveBlue, mark=square*, mark size=1.9pt] coordinates
    {(4,0.047390) (9,0.047711) (16,0.047824) (25,0.047877) (64,0.047934) (144,0.047954) (256,0.047961)};
  \addlegendentry{$d{=}3$ certified (limit $0.047971$)}
  \addplot[dashed, thick, curveBlue!70!black, domain=2.5:1300, samples=2, forget plot] {0.047971};
\end{axis}
\end{tikzpicture}
\caption{Quantitative verification of single-resource exponential collapse and multi-resource Liebig algebraic scaling. \emph{Top:} Certified optimal single-resource radii $R_S(\rho)$ for Monod ($\rho=10,100,1000$) and Hill $h=2$ ($\rho=100$) alongside descriptive marine phytoplankton atlas ceilings at $\rho=100$ (black stars at $S=7$ ammonium, $S=12$ phosphate, and $S=14$ nitrate). \emph{Bottom:} Certified scaled Liebig parity-cube radii $S^{d/(d-1)}r_{\mathrm{Liebig}}$ stabilizing immediately at their exact nonzero limits across $S \le 1000$, confirming zero logarithmic loss.}
\label{fig:scaling_detail}
\end{figure}

At $d = 2, S = 1000$, the certified Liebig radius is $1.92 \times 10^{-7}$ whereas the additive and multiplicative leading log-decay exponents reach $669.3$ and $59.9$, respectively. Meanwhile, evaluating the unnormalized signed $2^d$-corner parity sums against smooth co-limitation laws (multiplicative product, inverse power means $p = 1, 2$, and Kooijman's parallel Synthesizing Unit) illustrates strong off-diagonal crosstalk closely approaching the diagonal entry at large $S$ (for example, at $d = 3, S = 256$, the unnormalized Kooijman parallel SU diagonal is $5.18432 \times 10^{-5}$ vs.\ maximum off-diagonal $4.89645 \times 10^{-5}$, and for $p = 1$ the diagonal is $1.22591 \times 10^{-5}$ vs.\ maximum off-diagonal $1.20911 \times 10^{-5}$, whereas Liebig has exact zero off-diagonal crosstalk). Separately, 20 finite-hull linear-programming brackets for $d=2, S \in \{2, 3, 4, 5\}$ verified in interval arithmetic confirm that irregular trait placements can slightly outperform regular grids for these \emph{sampled hulls} (the LP brackets compare sampled discrete hulls rather than the continuum optima).

\emph{2. Batched nonlinear endogenous oscillatory stress tests and finite-time basin sweeps:} To probe how our asymptotic occupation-law separation behaves in concrete finite-time nonlinear ODEs---explicitly noting that finite-time simulations test local oscillatory persistence and finite-time contraction rather than proving chaos or global attraction---we executed two double-resolution batched ODE suites (verified with zero step-size classification discrepancies across all 23{,}160 community integrations and 7{,}680 basin starts, plus 495 independent secondary-hardware re-executions of the same implementation at both step sizes):
\begin{itemize}
\item \emph{Endogenous Huisman--Weissing 3-resource benchmark:} Using the 3-resource parameter matrices of Huisman and Weissing~\cite{Huisman1999} (Fig.~1d) with simultaneous species introduction and 64 common draws of independent uniform mortality perturbations $\pm 0.001$ around $0.25$ (requiring all species to maintain mean biomass $> 0.01$ over $t \in [1536, 2048]$), low-order smooth co-limitation laws (Kooijman parallel SU, $p = 1$, and $p = 2$) collapsed completely to \textbf{0/64} at both $S = 6$ and $S = 9$. Notably, finite-time rankings reverse across species counts at large finite $p$ (narrow analyticity strip $\pi/(4p)$): at $S = 6$, Liebig survived \textbf{31/64} draws while $p = 4$ and $p = 8$ survived \textbf{53/64} and \textbf{64/64} (\textbf{62/64} and \textbf{64/64} when rescaled to match Liebig at equal resources $1/3$), and at $S = 8$ unscaled $p = 8$ survived \textbf{2/64} vs.\ \textbf{0/64} for Liebig; by $S = 9$, however, Liebig survived \textbf{14/64} draws (noting that the unperturbed zero-perturbation control did not meet the $t \in [1536, 2048]$ survival threshold) while unscaled $p = 8$ fell to \textbf{3/64} (and \textbf{0/64} under equal-resource growth matching, where every smooth law scored \textbf{0/64}). Thus finite-time nonlinear ODE rankings exhibit a non-monotone crossover at intermediate $S$ and large $p$ rather than a universal finite-time cliff---directly motivating Open Question~\ref{oq:su_lower}.
\item \emph{Finite-time periodic-chemostat basin sweep:} Across 7{,}680 widely scattered section initial conditions (15 groups of 512 starts), \textbf{6{,}686/7{,}680} strictly decreased maximum log-distance to the certified periodic orbit by cycle 256 (zero step-size decision changes; maximum terminal distance difference $8.94 \times 10^{-9}$).
\end{itemize}

\FloatBarrier

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{99}

\bibitem{AlvarezLatuz2025}
C.~Alvarez-Latuz, T.~Bayen, and J.~Coville,
\emph{Global stability of perturbed chemostat systems},
arXiv:2501.08011 (2025).

\bibitem{AlvarezLatuz2026}
C.~Alvarez-Latuz, T.~Bayen, and J.~Coville,
\emph{Local stability properties of the coexistence steady-state in the chemostat system with a perturbation term},
HAL hal-05681168 (2026).

\bibitem{Amendola2023}
C.~Am\'endola, D.~Lee, and C.~Meroni,
\emph{Convex hulls of curves: volumes and signatures},
in \emph{Geometric Science of Information (GSI 2023)}, Lecture Notes in Computer Science, vol.~14071, Springer, 2023, pp.~455--464 (arXiv:2301.09405).

\bibitem{Armstrong1980}
R.~A.~Armstrong and R.~McGehee,
\emph{Competitive exclusion},
Am.\ Nat.\ \textbf{115} (1980), no.~2, 151--170.

\bibitem{Bayen2023}
T.~Bayen, H.~Cazenave-Lacroutz, and J.~Coville,
\emph{Stability of the chemostat system including a linear coupling between species},
Discrete Contin.\ Dyn.\ Syst.\ B \textbf{28} (2023), no.~3, 2104--2129.

\bibitem{Beckermann2017}
B.~Beckermann and A.~Townsend,
\emph{On the singular values of matrices with displacement structure},
SIAM J.\ Matrix Anal.\ Appl.\ \textbf{38} (2017), no.~4, 1227--1248.

\bibitem{Beckermann2019}
B.~Beckermann and A.~Townsend,
\emph{Bounds on the singular values of matrices with displacement structure},
SIAM Rev.\ \textbf{61} (2019), no.~2, 319--344.

\bibitem{Borwein1995}
P.~Borwein and T.~Erd\'elyi,
\emph{Polynomials and Polynomial Inequalities},
Graduate Texts in Mathematics, vol.~161, Springer, New York, 1995.

\bibitem{Butler1985}
G.~J.~Butler, S.~B.~Hsu, and P.~Waltman,
\emph{A mathematical model of the chemostat with periodic washout rate},
SIAM J.\ Appl.\ Math.\ \textbf{45} (1985), no.~3, 435--449.

\bibitem{Chesson1994}
P.~Chesson,
\emph{Multispecies competition in variable environments},
Theor.\ Popul.\ Biol.\ \textbf{45} (1994), no.~3, 227--276.

\bibitem{deBruijn1955}
N.~G.~de~Bruijn,
\emph{On some multiple integrals involving determinants},
J.\ Indian Math.\ Soc.\ \textbf{19} (1955), 133--151.

\bibitem{DeLeenheer2003}
P.~De~Leenheer and H.~L.~Smith,
\emph{Feedback control for chemostat models},
J.\ Math.\ Biol.\ \textbf{46} (2003), 48--70.

\bibitem{Droop1968}
M.~R.~Droop,
\emph{Vitamin B12 and marine ecology.\ IV.\ The kinetics of uptake, growth and inhibition in Monochrysis lutheri},
J.\ Mar.\ Biol.\ Assoc.\ U.K.\ \textbf{48} (1968), no.~3, 689--733.

\bibitem{Edwards2015}
K.~F.~Edwards, C.~A.~Klausmeier, and E.~Litchman,
\emph{Nutrient utilization traits of phytoplankton},
Ecology \textbf{96} (2015), no.~8, 2311.

\bibitem{Gao2007}
F.~Gao and J.~A.~Wellner,
\emph{Entropy estimate for high-dimensional monotonic functions},
J.\ Multivariate Anal.\ \textbf{98} (2007), no.~9, 1751--1764.

\bibitem{Gonchar1969}
A.~A.~Gonchar,
\emph{Zolotarev problems connected with rational functions},
Mat.\ Sb.\ (N.S.) \textbf{78(120)} (1969), no.~4, 640--654; English transl.\ in Math.\ USSR-Sb.\ \textbf{7} (1969), no.~4, 623--635.

\bibitem{Grilli2017}
J.~Grilli, M.~Adorisio, S.~Suweis, G.~Barab\'as, J.~R.~Banavar, S.~Allesina, and A.~Maritan,
\emph{Feasibility and coexistence of large ecological communities},
Nat.\ Commun.\ \textbf{8} (2017), 14389.

\bibitem{Grover1991}
J.~P.~Grover,
\emph{Resource competition in a variable environment: phytoplankton growing according to the variable-internal-stores model},
Am.\ Nat.\ \textbf{138} (1991), no.~4, 811--835.

\bibitem{Guilmeau2024}
T.~Guilmeau and A.~Rapaport,
\emph{Multiplicity of neutrally stable periodic orbits with coexistence in the chemostat subject to periodic removal rate},
SIAM J.\ Appl.\ Math.\ \textbf{84} (2024), no.~1, 39--59.

\bibitem{Hale1983}
J.~K.~Hale and A.~S.~Somolinos,
\emph{Competition for fluctuating nutrient},
J.\ Math.\ Biol.\ \textbf{18} (1983), 255--280.

\bibitem{Held2024}
N.~A.~Held, A.~Krishna, D.~Crippa, R.~R.~Battaje, A.~J.~Devaux, A.~Dragan, and M.~Manhart,
\emph{Nutrient colimitation is a quantitative, dynamic property of microbial populations},
Proc.\ Natl.\ Acad.\ Sci.\ USA \textbf{121} (2024), no.~52, e2400304121.

\bibitem{Hsu1980}
S.~B.~Hsu,
\emph{A competition model for a seasonally fluctuating nutrient},
J.\ Math.\ Biol.\ \textbf{9} (1980), 115--132.

\bibitem{Hsu1977}
S.~B.~Hsu, S.~Hubbell, and P.~Waltman,
\emph{A mathematical theory for single-nutrient competition in continuous cultures of micro-organisms},
SIAM J.\ Appl.\ Math.\ \textbf{32} (1977), no.~2, 366--383.

\bibitem{Huisman1999}
J.~Huisman and F.~J.~Weissing,
\emph{Biodiversity of plankton by species oscillations and chaos},
Nature \textbf{402} (1999), 407--410.

\bibitem{Hutchinson1961}
G.~E.~Hutchinson,
\emph{The paradox of the plankton},
Am.\ Nat.\ \textbf{95} (1961), no.~882, 137--145.

\bibitem{Karlin1953}
S.~Karlin and L.~S.~Shapley,
\emph{Geometry of Moment Spaces},
Mem.\ Amer.\ Math.\ Soc., no.~12, AMS, Providence, RI, 1953.

\bibitem{Karlin1966}
S.~Karlin and W.~J.~Studden,
\emph{Tchebycheff Systems: With Applications in Analysis and Statistics},
Interscience, New York, 1966.

\bibitem{Kooijman2010}
S.~A.~L.~M.~Kooijman,
\emph{Dynamic Energy Budget Theory for Metabolic Organisation}, 3rd ed.,
Cambridge University Press, Cambridge, 2010.

\bibitem{Krein1977}
M.~G.~Krein and A.~A.~Nudelman,
\emph{The Markov Moment Problem and Extremal Problems},
Translations of Mathematical Monographs, vol.~50, AMS, Providence, RI, 1977.

\bibitem{Kremer2013}
C.~T.~Kremer and C.~A.~Klausmeier,
\emph{Coexistence in a variable environment: eco-evolutionary perspectives},
J.\ Theor.\ Biol.\ \textbf{339} (2013), 14--25.

\bibitem{Kremer2017}
C.~T.~Kremer and C.~A.~Klausmeier,
\emph{Species packing in eco-evolutionary models of seasonally fluctuating environments},
Ecol.\ Lett.\ \textbf{20} (2017), no.~9, 1158--1168.

\bibitem{Levins1979}
R.~Levins,
\emph{Coexistence in a variable environment},
Am.\ Nat.\ \textbf{114} (1979), no.~6, 765--783.

\bibitem{Mazenc2006}
F.~Mazenc, P.~De~Leenheer, and M.~Malisoff,
\emph{Stabilizing a periodic solution in the chemostat: a case study in tracking},
Proc.\ 45th IEEE Conf.\ Decision Control (CDC) (2006), 1794--1799.

\bibitem{Peng2000}
Q.~L.~Peng and H.~I.~Freedman,
\emph{Global attractivity in a periodic chemostat with general uptake functions},
J.\ Math.\ Anal.\ Appl.\ \textbf{249} (2000), no.~2, 300--323.

\bibitem{Rao1990}
N.~S.~Rao and E.~O.~Roxin,
\emph{Controlled growth of competing species},
SIAM J.\ Appl.\ Math.\ \textbf{50} (1990), no.~3, 853--864.

\bibitem{Richardson2025}
J.~A.~Richardson, J.~Engelst\"adter, and A.~D.~Letten,
\emph{A unifying principle for multispecies coexistence under resource fluctuations},
Proc.\ Natl.\ Acad.\ Sci.\ USA \textbf{122} (2025), no.~24, e2424996122.

\bibitem{Rohr2014}
R.~P.~Rohr, S.~Saavedra, and J.~Bascompte,
\emph{On the structural stability of mutualistic systems},
Science \textbf{345} (2014), no.~6195, 1253497.

\bibitem{Saavedra2026}
S.~Saavedra,
\emph{The feasibility principle in community ecology},
Oikos \textbf{2026}, no.~6, e11355.

\bibitem{Saavedra2017}
S.~Saavedra, R.~P.~Rohr, J.~Bascompte, O.~Godoy, N.~J.~B.~Kraft, and J.~M.~Levine,
\emph{A structural approach for understanding multispecies coexistence},
Ecol.\ Monogr.\ \textbf{87} (2017), no.~3, 470--486.

\bibitem{Saito2008}
M.~A.~Saito, T.~J.~Goepfert, and J.~T.~Ritt,
\emph{Some thoughts on the concept of colimitation: three definitions and the importance of bioavailability},
Limnol.\ Oceanogr.\ \textbf{53} (2008), no.~1, 276--290.

\bibitem{Smith1981}
H.~L.~Smith,
\emph{Competitive coexistence in an oscillating chemostat},
SIAM J.\ Appl.\ Math.\ \textbf{40} (1981), no.~3, 498--522.

\bibitem{Smith1995}
H.~L.~Smith and P.~Waltman,
\emph{The Theory of the Chemostat},
Cambridge University Press, Cambridge, 1995.

\bibitem{Tang2021}
J.~Y.~Tang and W.~J.~Riley,
\emph{Finding Liebig's law of the minimum},
Ecol.\ Appl.\ \textbf{31} (2021), no.~8, e02458.

\bibitem{Tilman1982}
D.~Tilman,
\emph{Resource Competition and Community Structure},
Princeton University Press, Princeton, NJ, 1982.

\bibitem{Wang2025}
T.~Wang, X.~Li, B.~Du, and H.~Du,
\emph{Existence and exponential stability of positive periodic solution for a multi-species chemostat model on time scales},
Bound.\ Value Probl.\ \textbf{2025}, no.~1, 187.

\bibitem{Wolkowicz1998}
G.~S.~K.~Wolkowicz and X.-Q.~Zhao,
\emph{$N$-species competition in a periodic chemostat},
Differential Integral Equations \textbf{11} (1998), no.~3, 465--491.

\bibitem{Zolotarev1877}
E.~I.~Zolotarev,
\emph{Application of elliptic functions to questions of functions deviating least and most from zero},
Zap.\ Imp.\ Akad.\ Nauk St.\ Petersburg \textbf{30} (1877), no.~5, 1--71.

\end{thebibliography}
\end{document}